\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,booktabs,xcolor,fancyhdr,tikz,needspace,microtype}
\definecolor{sea}{HTML}{006862}
\definecolor{ink}{HTML}{192F42}
\definecolor{rust}{HTML}{963F1F}
\definecolor{mist}{HTML}{EDF5F4}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={The Configuration LP for Restricted Assignment},pdfauthor={Klaus Jansen}}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\OPT}{\operatorname{OPT}}

\newcommand{\txt}[1]{\par\Needspace{3\baselineskip}\noindent\textbf{\color{sea}#1}\quad}
\newcommand{\note}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\endgroup\par\medskip}

\allowdisplaybreaks[1]
\newtheorem{theorem}[thm]{Theorem}
\usetikzlibrary{positioning,arrows.meta,calc}
\newcommand{\partguide}{\clearpage\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup\clearpage}
\newtheorem{headline}{Theorem}

\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\color{sea}PAPER I\hfill RESEARCH DRAFT\quad / \quad 2 JANUARY 2027\par}
\vspace*{5mm}
{\LARGE\bfseries\color{ink}The Configuration LP for Restricted Assignment\par}
\vspace{2mm}
{\large\color{sea}Separating the configuration LP gaps for two and three choices\par}
\vspace{3mm}
{\large Klaus Jansen\par}
\vspace{3mm}\hrule\vspace{2mm}
\paragraph{Abstract.}
A job has the same processing time on every machine on its eligibility list. We construct instances in which the configuration LP admits height \(16r+3\), whereas an integral assignment needs height \(27r+5\). Even when all jobs with three choices are arbitrarily far apart, the ratio approaches \(27/16\). Together with the universal upper bound in Paper II, this separates the worst-case gaps for two and three choices by at least $1/48$ (Theorem~\ref{sepheadline}).

With precisely two distinct choices per job we obtain a finite ratio of $14/9$ on a planar multigraph of treewidth two and maximum degree seven. Section~\ref{nine:section} proves that $14/9$ is exact among all instances with integer weights and LP optimum nine. The main step is to increase the probability that a locally forced job can be absent in an LP solution. Two upper bounds identify sharp limitations of recursive constructions. We also prove coNP-completeness of recognizing a gap above $3/2$ on planar multigraphs with five job weights.

\paragraph{How to read the constructions.}
A local LP configuration specifies one machine's jobs. Only their inclusion probabilities must agree across machines. To follow the three-choice example, start at the top block and trace the high loads through the next two levels. For the two-choice examples, compare the number of network jobs a vertex can take integrally with its expected number in the LP. Section~\ref{new:fourteen} gives the largest two-choice gap and Section~\ref{new:recognition} the recognition theorem.

\begin{center}
\begin{tabular}{lrrr}\toprule
Construction & Choices & LP height & Integral height\\\midrule
Three levels & $2,3$ & $16r+3$ & $27r+5$\\
Two connections per block & $2$ & $13$ & $20$\\
Transfer with one nested connection & $2$ & $11$ & $17$\\
Triangle pins & $2$ & $9$ & $14$\\
Asymmetric connection & $2$ & $15$ & $23$\\\bottomrule
\end{tabular}
\end{center}
\clearpage
\phantomsection
\addcontentsline{toc}{section}{Introduction and main results}
\markboth{Main results}{}
{\Large\sffamily\bfseries\color{ink}Introduction and main results\par}\medskip

At a trial height $T$, each machine chooses a probability distribution on eligible subsets of total processing time at most $T$. Every job must be covered with total probability at least one across its machines. Write $T_{\rm conf}$ for the least feasible height and $\OPT$ for the least makespan of a single assignment. The question is how much the independent choices of local distributions can save.

\paragraph{Earlier bounds.}
For Restricted Assignment, Svensson~\cite{sven} proved the configuration LP upper bound $33/17$. Jansen and Rohwedder~\cite{clp} improved it to $11/6$ and obtained $1.749$ for Graph Balancing~\cite{jr}. We ask whether allowing a third machine can increase the worst-case gap.

\begin{headline}[Three eligible machines suffice]
For all integers $r\ge1$ and $s\ge3$, there is an instance with two or three eligible machines per job such that
\[
  T_{\rm conf}=16r+3,\qquad \OPT=27r+5.
\]
The jobs having three choices are pairwise at distance at least $s$ in the bipartite graph joining jobs to their eligible machines.
\end{headline}
Theorem~\ref{seriesgap} gives $32/19$ for $r=1$. The ratio increases to $27/16$. The construction forces load from one level to the next in every integral assignment. The fractional distributions can share the connecting jobs across levels.

\begin{headline}[Two choices at height nine]
A connected planar multigraph of treewidth two and maximum degree seven has $T_{\rm conf}=9$ and $\OPT=14$. The same two optima occur on a simple graph. For positive integral weights and at most two choices, feasibility at nine always yields an assignment of height at most fourteen in polynomial time.
\end{headline}
Theorems~\ref{new:best} and~\ref{nine:th} give the matching bounds. Section~\ref{simpleextension} removes parallel edges without claiming the same degree or planarity. The upper bound uses a finite certificate and requires the stated integer scale.

\begin{headline}[Recognizing a gap]
For each fixed rational $13/9\le\lambda<14/9$, deciding whether $\OPT/T_{\rm conf}>\lambda$ is coNP-complete even on planar loopless multigraphs of degree at most seven and multiplicity at most three with weights in $\{1,4,5,8,9\}$.
\end{headline}
For the comparison $\ge\lambda$ the interval is $(13/9,14/9]$. Theorem~\ref{new:hard} fixes the LP optimum at nine in the reduction. The two integral optima differ by a factor of $14/13$.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Why a third choice changes the worst-case gap}
{\Large\sffamily\bfseries\color{ink}Why a third choice changes the worst-case gap\par}
\paragraph{Comparing the same relaxation.}
For a class $\mathcal C$ of finite instances with positive rational weights and nonempty lists, write
\[
 G(\mathcal C)=\sup_{I\in\mathcal C,\ T_{\rm conf}(I)>0}
       \frac{\OPT(I)}{T_{\rm conf}(I)} .
\]
Here $T_{\rm conf}$ is the threshold of the full configuration LP throughout. Let $\mathrm{RA}_k$ restrict every list to at most $k$ machines. Then $\mathrm{GB}=\mathrm{RA}_2$, allowing loops for fixed jobs and parallel edges for different jobs. Write $\mathrm{RA}$ for unrestricted lists. Clearing denominators scales both optima equally.

\begin{headline}[Strict separation of the worst-case gaps]\label{sepheadline}
Using the Graph Balancing bound of Paper II~\cite{paperII}, we have
\[
 \frac{14}{9}\le G(\mathrm{GB})\le\frac53
 <\frac{27}{16}\le G(\mathrm{RA}_3)\le G(\mathrm{RA})\le\frac{11}{6}.
\]
In particular $G(\mathrm{RA}_3)-G(\mathrm{GB})\ge1/48$.
\end{headline}
\begin{proof}
Theorem~\ref{new:best} supplies the first lower bound. Theorem A of Paper II constructs, for every Graph Balancing instance, an orientation of load at most $5T_{\rm conf}/3$. The integral optimum is at most that load. Taking the supremum preserves this upper bound. This step uses the comparison with the LP threshold. An approximation guarantee relative to $\OPT$ alone would not suffice.

Already $r=1$ in Theorem~\ref{seriesgap} gives $32/19-5/3=1/57>0$. For every $r\ge1$ the same theorem yields
\[
 G(\mathrm{RA}_3)\ge\frac{27r+5}{16r+3}
 =\frac{27}{16}-\frac{1}{16(16r+3)} .
\]
Letting $r$ grow gives the claimed lower bound, even if no instance attains the limit. The remaining inequalities follow from inclusion and~\cite{clp}. Subtracting $5/3$ from $27/16$ gives $1/48$.
\end{proof}
Every two-choice example also belongs to Restricted Assignment with the same ratio. Even a sequence approaching the supremum for Graph Balancing stays below the finite three-choice ratio $32/19$. The exact suprema remain open here.

\paragraph{Consequences for the support of an LP solution.}
Encz, Mastrolilli and Vercesi~\cite{emv} proposed in Conjecture~10 that a half-integral configuration solution always exists at the optimal integer threshold. After removing excess coverage, such a solution uses at most two machines per job. Wu~\cite{wu} disproved the conjecture and ruled out every fixed support bound. Failure of that reduction alone leaves open whether the two gap values coincide. Theorem~\ref{sepheadline} compares the values directly.

\paragraph{Earlier recognition results.}
Shavit~\cite{witness} identifies a minimum six-job witness for the two-weight gap $3/2$ and proves coNP-completeness of recognizing such gaps at LP height two. Theorem~\ref{new:hard} treats planar instances of bounded degree at LP height nine and includes thresholds strictly above $3/2$.

\partguide
\section{The gap and its meaning}
For an instance \(I\) with positive processing times let \(\OPT\) denote the minimum, over eligible assignments of all jobs, of the maximum machine load. The configuration LP keeps whole sets of jobs on individual machines but reconciles different machines only through the coverage of individual jobs. Our example exploits this difference. A machine may have enough probability left to cover part of a connecting job even though two heavily loaded machines cannot accommodate it integrally.

Svensson~\cite{sven} and Jansen and Rohwedder~\cite{clp} use the configuration LP for upper bounds. The latter report a lower bound of \(3/2\). Here we give a direct family, then control both list length and distance without changing either optimum. We use no assumption about the structure of extreme points.

Throughout, \(s\) is an integer with \(s\ge3\). Distance is measured in the bipartite incidence graph of jobs and machines. We show that the configuration LP alone cannot yield a bound of \(5/3\) on the ratio between the integral and fractional optima.
A machine chooses a probability distribution over subsets of its eligible jobs having total size at most $T$. Each job needs total inclusion probability at least one across its listed machines. Let $T_{\rm conf}$ be the least such $T$. Excess probability may be discarded by deleting the job in a suitable fraction of the configurations containing it.

\begin{theorem}\label{seriesgap}
For every integer $r\ge1$ and every desired separation $s\ge3$ there is an instance with two or three choices per job and
\[
           T_{\rm conf}=16r+3,\qquad \OPT=27r+5 .
\]
Only jobs of the largest size have three choices and their pairwise incidence distances are at least $s$. This gives the finite example $32/19>5/3$ and a limiting LP gap of $27/16$. The result concerns the relaxation alone.
\end{theorem}
\begin{thm}[Exactly two choices]\label{two}
There is a planar instance of Graph Balancing on $3572$ machines with $8513$ jobs, treewidth two and maximum degree eleven, with $T_{\rm conf}=13$ and $\OPT=20$.
\end{thm}
The proof in Section~\ref{ch:Twenty} needs no three-choice job, even inside the private attachments. Appendix~\ref{ch:Depth} proves a matching upper bound within the stated recursive family. Appendix~\ref{ch:Relay} gives a different planar construction with fewer vertices and ratio $23/15$. The recursive restriction is essential for the upper bound. In particular it excludes the terminal construction in Section~\ref{new:begin}.

\begin{thm}[Larger two-choice gaps]
There are connected planar multigraphs of treewidth two giving $17/11$ and $14/9$ with maximum degrees nine and seven, respectively. On planar multigraphs of maximum degree seven with weights in $\{1,4,5,8,9\}$ it is coNP-complete to decide if the gap is strictly greater than $\lambda$, for every fixed rational $13/9\le\lambda<14/9$.
\end{thm}
The proofs are in Theorems~\ref{new:gap}, \ref{new:best} and~\ref{new:hard}. Corollary~\ref{nine:exact} proves sharpness at integer threshold nine without a structural assumption on the graph. The intermediate upper bounds in Theorems~\ref{new:cap} and~\ref{new:sharp14} hold for the respective specified families only. The SAT reduction compares integral heights 13 and 14, yielding no approximation hardness above $3/2$.

\paragraph{The cost of restricting support.}
For the instance in Theorem~\ref{seriesgap}, suppose a feasible LP solution at height $T$ uses at most two positive machine marginals per job. Delete all other choices. Every positive-mass configuration remains available, since a deleted incidence had zero marginal. The restricted instance is a Graph Balancing instance of LP threshold at most $T$. Its integral optimum is at least the original optimum, since every remaining assignment was originally eligible. Thus Paper II gives
\[
 27r+5\le\frac53T,\qquad
 T\ge\frac35(27r+5)=16r+3+\frac r5 .
\]
Consequently at every feasible height below this last bound, some job has all three marginals positive. This holds for every prescribed distance $s$ between three-choice jobs. The lower bound on the factor by which the threshold must increase tends to $81/80$.

\paragraph{The limiting three-choice value.}
For every finite parameter,
\[
 \frac{27r+5}{16r+3}-\frac53=\frac{r}{3(16r+3)}>0,\qquad
 \frac{27}{16}-\frac{27r+5}{16r+3}=\frac{1}{16(16r+3)}.
\]
The ratio is \(27/16-1/(16(16r+3))\). It increases with \(r\), so the supremum of the LP gap over this family is \(27/16\). This gives a lower bound on the worst-case gap. It gives no hardness of approximation relative to \(\OPT\).

\clearpage
\section{Why every integral assignment needs a high machine}
\txt{Proof idea.}
The integral lower bound uses three levels. A large load at the first level prevents certain large loads at the second, forcing one at a different machine. At the third level all possibilities will be forbidden. The fractional distributions spread the critical root job over many machines. We give their probabilities explicitly so the two arguments can be compared.

\txt{Local construction.}
Use the sizes
\[
 a=5r+1,\qquad b=2a+r=11r+2,\qquad T=3a+r=16r+3 .
\]
For $k\ge3$, a block of order $k$ has $k$ disjoint machine triples $(A_i,B_i,C_i)$ and one root job of size $T$ eligible on all $A_i$. In each triple introduce five further jobs, suppressing the index as follows.
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Job & Size & Eligible machines\\
\midrule
Link & $b$ & $A,B$\\
Large job & $T$ & $B,C$\\
Three distinct parts & $a$ each & $A,C$\\
\bottomrule
\end{tabular}
\end{center}
Say a machine is \emph{high} if its jobs from its own block give load at least $T+2a$. In a schedule of makespan below $T+b$, consider a triple receiving the root. The link must go to $B$ and the large job to $C$. Thus one of $A,C$ receives at least two parts. Every block must have a high $A$ or a high $C$. Only the jobs of this block enter the definition of high. Connecting jobs can increase the actual load but cannot invalidate this lower bound. In particular, if the root is at $A_i$, a link there would already give $T+b$, and once the link is at $B_i$ the same calculation excludes the large job at $B_i$. Thus both $A_i$ and $C_i$ start with $T$ before distributing their three parts.

\txt{Connecting two machines.}
An ordinary connection is a single job of size $r$ with these two choices. A split connection consists of $2r-1$ distinct jobs of size one, each with the same two choices. Either connection precludes both endpoints from being high in a schedule below $T+b$, since the loads are integral and
\[
  (T+b-1)-(T+2a)=r-1 .
\]
An ordinary job needs $r$ units on one endpoint, and the split jobs need $2r-1>2(r-1)$ units between the two. The split connection will let us use a single spare unit in certain LP configurations.

\txt{Three levels.}
All blocks use separate machines and separate local jobs.
\begin{enumerate}
\item Start with one top block of order eight. For each of its sixteen machines of type $A$ or $C$, say $v$, create a middle block of order $m=40r$. Make an ordinary connection from $v$ to each of the $m$ machines of type $C$ in that middle block.
\item For every middle machine of type $A$, say $w$, create a bottom block of order $n=8r$. Connect $w$ to all $2n$ machines of type $A$ or $C$ in that block. Use a split connection to its $A_1$ and ordinary connections to the other $2n-1$ machines.
\end{enumerate}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},box/.style={draw=sea,fill=mist,rounded corners,align=center,minimum height=1.2cm,minimum width=3cm}]
\node[box] (a) at (0,0) {Top block\\high $A$ or $C$};
\node[box] (b) at (5.3,0) {Middle block\\high $A$};
\node[box] (c) at (10.6,0) {Bottom block\\no high $A$ or $C$};
\draw[->,thick,sea] (a)--node[above]{exclude} node[below]{all $C$} (b);
\draw[->,thick,sea] (b)--node[above]{exclude} node[below]{all $A,C$} (c);
\end{tikzpicture}

\small One chain of implications under a makespan strictly below \(T+b\).
\end{center}
\begin{lem}\label{integral}The three-level instance has optimum \(T+b\).\end{lem}
\begin{proof}
Suppose the makespan is below $T+b$. Choose a high $A$ or $C$ at the top and consider its middle block. No $C$ there can be high, since its connection to the top would have two high endpoints. Thus a middle $A$ is high. Its bottom block has neither a high $A$ nor a high $C$, a contradiction.

For a matching upper bound, in every block put the root on the first $A$. In that triple put the link at $B$, the large job at $C$, and two parts at $A$ and one at $C$. In all other triples place the link at $A$, the large job at $B$, and the three parts at $C$. Local loads are at most $T+2a$. Assign each ordinary connection to its endpoint on the lower level. For a split connection assign $r$ jobs to the bottom endpoint and $r-1$ to the middle endpoint. Each machine receives extra load at most $r$, since a middle $A$ has no ordinary connection from above and has just one split connection below.
\end{proof}

\section{Local distributions at the fractional threshold}
\paragraph{Choice of the block orders.}
Each middle \(A\) will select five ordinary connecting jobs with probability \(1-4/m\). Its bottom block leaves an expected \(5-4/n\) of those jobs for the middle machine. Thus we need \(5(1-4/m)=5-4/n\), or \(m=5n\). The choice \(n=8r\) then gives sufficient probability for the split jobs.
\txt{The LP distributions.}
Write $R,L,H$ for the root, link and large job, and $jP$ for a uniformly chosen subset of $j$ local parts. Write $jE$ for $j$ incident ordinary connecting jobs. At a top machine choose these uniformly. A single $E$ at a middle $C$ or at a bottom $C$ is unique. At a bottom $A$, let $F$ denote all jobs of its connection, including all $2r-1$ jobs if it is split. Finally, $S$ denotes one uniformly chosen split job at a middle $A$.

In every block of order $k$, use $L$ alone at $B$ with probability $1/k$ and $H$ alone otherwise. The remaining distributions are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Level & Machine & Configurations with probabilities in parentheses\\
\midrule
Top & $A$ & $R\ (1/8),\quad L+P\ (5/8),\quad L+4E\ (2/8)$\\
    & $C$ & $H\ (1/8),\quad 3P\ (5/8),\quad 2P+4E\ (2/8)$\\
\addlinespace
Middle & $A$ & $R\ (1/m),\quad L+P\ (3/m),\quad L+5E+S\ (1-4/m)$\\
       & $C$ & $H\ (1/m),\quad 3P+E\ (1-1/m)$\\
\addlinespace
Bottom & $A$ & $R\ (1/n),\quad L+P\ (3/n),\quad L+F\ (1-4/n)$\\
       & $C$ & $H\ (1/n),\quad 3P+E\ (1-1/n)$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lem}The fractional threshold is exactly \(T\).\end{lem}
\begin{proof}
Every listed configuration fits. In particular $b+a=3a+r=b+5r+1=T$. The top configurations with four connections fit since $2a<b$ and $4r\le a$. At the bottom $2r-1\le a$. Each root has total probability $k\cdot(1/k)=1$. For a link, $A$ contributes $1-1/k$ and $B$ contributes $1/k$. For a large job, $B$ contributes $1-1/k$ and $C$ contributes $1/k$. The total expected number of parts at $A,C$ together is $(5+3\cdot5+2\cdot2)/8=3$ in a top triple and $3/k+3(1-1/k)=3$ in either other type of triple. Thus each part has coverage one by symmetry.

A top $A$ or $C$ includes one ordinary job in expectation among $m$ possibilities, giving each probability $1/m$. Its middle $C$ contributes $1-1/m$.

For a middle $A$ let $\beta=1-4/m$. To cover ordinary jobs going to its bottom block, the middle endpoint must contribute $4/n$ for each of the $n-1$ jobs to bottom $A$ machines and $1/n$ for each of the $n$ jobs to bottom $C$ machines. The total needed is
\[
             (n-1)\frac4n+n\frac1n=5-\frac4n=5\beta .
\]
Here is an explicit choice of the five jobs in $L+5E+S$. Put $\theta=1/\beta-1$, which lies in $[0,1]$ since $\beta\ge9/10$. Choose two jobs leading to bottom $C$ machines with probability $\theta$ and one otherwise. Fill the five places with jobs leading to bottom $A$ machines. Choose uniformly without replacement within each class, independently of $S$. There are at least seven jobs in each class. The unconditional probabilities per job are
\[
  \frac{\beta(1+\theta)}{n}=\frac1n
     \quad\text{for a bottom } C,\qquad
  \frac{\beta(4-\theta)}{n-1}
      =\frac{5\beta-1}{n-1}=\frac4n
     \quad\text{for a bottom } A .
\]

Each split job receives probability $1-4/n$ at the bottom $A_1$ and $\beta/(2r-1)$ at the middle $A$. This suffices because
\[
        \beta=1-\frac{1}{10r}\ \ge\ 1-\frac{1}{2r}
               =(2r-1)\frac4n .
\]
For exact coverage, keep the selected split job in the last middle $A$ configuration with conditional probability
\[
 \pi=\frac{4(2r-1)}{n\beta}=\frac{10r-5}{10r-1}.
\]
Otherwise omit it, retaining all five ordinary jobs. This changes no other marginal. Indeed $0<\pi<1$ for every $r\ge1$ and the new middle marginal per split job is $\beta\pi/(2r-1)=4/n$. Thus all jobs are covered at threshold $T$. A job of size $T$ rules out smaller thresholds.
\end{proof}

\paragraph{Worked example for \(r=1\).}
Here \(a=6,b=13,T=19\), \(m=40,n=8\). A high machine has load at least \(31\), so at a target of \(31\) it cannot take a single unit. The split connection is one unit job. At a middle \(A\), before thinning, the three configurations have loads \(19,19,19\) and probabilities \(1/40,3/40,36/40\). Its seven ordinary jobs going to bottom \(A\)'s need total marginal \(7/2\), and the eight going to bottom \(C\)'s need one more. This equals \(5\cdot36/40\). The split job receives \(1/2+36/40\), from which one can discard \(2/5\). The integral schedule has makespan \(32\).

\section{Restricting and separating the lists}
\begin{lem}One can reduce the root lists to length at most three while preserving both thresholds.\end{lem}
\begin{proof}
In a block of order $k$, replace the root by $k-1$ jobs of size $T$ and introduce $k-2$ private machines $D_1,\ldots,D_{k-2}$. The lists of the new jobs are
\[
  \{A_1,D_1\},\qquad
  \{D_{i-1},A_i,D_i\}\quad(2\le i\le k-2),\qquad
  \{D_{k-2},A_{k-1},A_k\}.
\]
Below $2T$ each private machine takes at most one job. Hence some replacement job uses an $A_j$. Keep one such placement as the old root and delete the other replacement jobs in this block. Doing this in all blocks gives a schedule of the original instance without increasing any load on the original machines.

Conversely, to realize a root at $A_j$, put job $t=\min(j,k-1)$ there. Put each job $i<t$ at $D_i$ and each job $i>t$ at $D_{i-1}$. These placements use each private machine exactly once. Since $T+b<2T$, the two maps preserve the integral optimum.

For the LP, mix these $k$ placements uniformly. At each $D_i$ use the induced distribution of singletons. At $A_j$ replace the old root in its configuration by job $\min(j,k-1)$, keeping its probability $1/k$. These are exactly the marginals of the uniform mixture, including the two possible original machines for the last job. All replacement jobs have coverage one. The other marginals are unchanged, and a size-$T$ job still forces threshold at least $T$.
\end{proof}
\begin{lem}The three-choice jobs can be separated by incidence distance at least \(s\) without changing either threshold.\end{lem}
\begin{proof}
For each incidence of a three-choice job $J$ with an old machine $v$, create a separate chain of private machines $U_1,\ldots,U_s$ and write $U_{s+1}=v$. Replace $v$ on the list of $J$ by $U_1$. For $1\le i\le s$ add a job $F_i$ of size $T$ with list $\{U_i,U_{i+1}\}$.

If $J$ was assigned to $v$, put $J$ on $U_1$ and send every $F_i$ to $U_{i+1}$. On an unchosen chain send every $F_i$ to $U_i$. Conversely, below $2T$ the presence of $J$ at $U_1$ forces $F_1$ to $U_2$ and inductively $F_s$ to $v$. Assign $J$ to this $v$ and discard all chain jobs. Each restored job replaces a distinct job of the same size, so the load cannot increase. This proves equality of the integral optima.

For the LP, let $p$ be the old inclusion probability of $J$ at $v$ and write $F_0=J$. At $U_i$ choose the singleton $F_{i-1}$ with probability $p$ and $F_i$ with probability $1-p$. At $v$ rename the old occurrence of $J$ as $F_s$. Each $F_i$ has coverage $(1-p)+p=1$. The sum of the three marginals of $J$ stays one. All new configurations fit at $T$, and no smaller threshold is possible.

A path from $J$ to its first old machine has at least $2s+1$ incidence edges. The private chains of distinct three-choice jobs are disjoint, so the distance between two such jobs is at least $4s+2$.
\end{proof}
\begin{proof}[Conclusion of the main theorem]
First replace the roots in every block, then lengthen the incidences on the resulting three-choice lists. In both operations the reverse integral map only needs to handle schedules of height strictly less than $T+b$. Such schedules have height below $2T$ because $T-b=a>0$. The forward maps preserve the explicit schedule at $T+b$ and carry the displayed local distributions to height $T$. The two transformations preserve \(T\) and \(T+b\), and only the root replacements can have three choices. Substitution gives \(T=16r+3\) and \(T+b=27r+5\) as required.
\end{proof}

\clearpage\section{A two-choice construction of treewidth two}\label{ch:Twenty}
\subsection{Result and proof strategy}\label{Twenty-1}
A job is an undirected edge with positive weight. We assign it to
one of its two distinct endpoints. Parallel edges represent distinct
jobs. The load at a vertex is the sum of the assigned weights.
The integral optimum is the smallest possible maximum load.

For the full configuration LP at height $T$, each vertex chooses a
distribution on subsets of its incident jobs of total weight at most
$T$. The probabilities of including each job at its two endpoints
must add to one. The definition with coverage at least one is
equivalent since one can discard surplus occurrences.

\begin{thm}\label{Twenty:main}
There is a planar multigraph with $3572$ vertices, $8513$ jobs,
maximum degree eleven and weights $1,3,4,6,7,11,13$ for which the LP
optimum is $13$ and the integral optimum is $20$. Consequently
both Graph Balancing and Restricted Assignment have full
configuration LP integrality gap at least
\[
      \frac{20}{13}=\frac32+\frac{1}{26}
          =1.5384615\ldots .
\]
\end{thm}
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} established approximation
hardness below $3/2$. Jansen, Land and Maack~\cite{jlm} exhibited
a $3/2$ configuration LP gap with two sizes. Jansen and
Rohwedder~\cite{jr} obtained a general upper bound of $1.749$
and asked whether the gap could equal $3/2$. The graph in
Theorem~\ref{Twenty:main} is also a Restricted Assignment instance with
exactly the same configurations.

\txt{The counting idea.}
Use 76 identical blocks and 77 weight-six jobs between blocks.
At height 19 each block accepts at most one. At LP height 13
each block can take an expected $77/76$. Two different connections
inside a block are responsible for this difference. Each uses two
separate unit jobs at one end. At height 19 we can force both of
them away from the same vertex. In the LP we can distribute them
across different rounds.

\note{The comparison is between two values on a single input. It
does not establish approximation hardness above $3/2$.}

\subsection{Forcing a job below height twenty}\label{Twenty-2}
Throughout, a count is a number of rounds out of 76. Rounds at
different vertices need not occur simultaneously. The counts
at the endpoints of every job must add to 76.

For $s\in\{7,11\}$ a \emph{pin of size $s$ at $z$} consists of
a job $dz$ of size $s$ with private vertices $d,p,a,b$, jobs $dp,pa,ab$
of sizes $13,7,13$, and six parallel jobs of weights $1,1,1,3,3,4$ between $p,b$.
Every use of a pin has its own four private vertices.

\begin{center}
\begin{tikzpicture}[vertex/.style={circle,draw=sea,fill=mist,thick,minimum size=8mm}]
\foreach \n/\xx/\yy in {z/0/0,d/2.1/0,p/4.2/0,a/7/1.1,b/7/-1.1}
\node[vertex] (\n) at (\xx,\yy) {$\n$};
\draw[very thick,rust] (z)--node[above]{$s$}(d);
\draw[thick] (d)--node[above]{$13$}(p)--node[above]{$7$}(a)--node[right]{$13$}(b);
\draw[double,double distance=2pt,thick] (p)--node[below left]{$\Sigma=13$}(b);
\end{tikzpicture}
\end{center}

\begin{lem}
In any orientation of height at most $19$ the job $dz$ goes to $z$.
With this choice the private vertices admit height $13$.
At LP height $13$ the job $dz$ can have count $52$ at $z$.
\end{lem}
\begin{proof}
If $d$ receives $dz$, then $p$ must take $dp$ as $7+13=20$.
Next $a$ must take $pa$ and $b$ must take $ab$. Each of $p,b$
has residual capacity six for the bundle of total weight thirteen, which is impossible.
Conversely when $z$ receives $dz$, send $dp,pa,ab$ to $d,p,a$
respectively and the entire bundle to $b$.

The following distributions show the LP claim.
\begin{center}
\begin{tabular}{cll}\toprule
Vertex & 24 rounds & 52 rounds\\\midrule
$d$ & $dz$ & $dp$\\
$p$ & $dp$ & $pa$ and a subset of weight six\\
$a$ & $pa$ & $ab$\\
$b$ & $ab$ & the entire bundle\\\bottomrule
\end{tabular}
\end{center}
At $p$ repeat the following thirteen rows four times. In five rows take both threes. For each of the three pairs of unit jobs use two rows containing that pair and the four. For each three use one row containing it and all three units. Each row has weight six. A three occurs $5+1$ times, the four occurs $3\cdot2$ times, and a unit occurs $2\cdot2+2$ times. Thus every bundle job has count $24$ at $p$ and $52$ at $b$. The other counts are complementary by the table.
\end{proof}

\subsection{A connection with two unit jobs}\label{Twenty-3}
A connection between $v$ and $X$ has five new vertices
$W,C_1,C_2,F_1,F_2$. Give $W$ an eleven pin and each $F_i$
a seven pin. There are two unit jobs $U,V$ between $v$ and $W$
and a job $S$ of size six between $X$ and $W$. Inside the
connection add the four unit spokes $c_i=WC_i$, $f_i=WF_i$,
two sixes between each $C_i,F_i$, and a job $J=C_1C_2$ of
size thirteen.
\begin{center}
\begin{tikzpicture}[site/.style={circle,draw=sea,very thick,minimum size=8mm,fill=mist},every node/.style={font=\small}]
\node[site] (w) at (0,0) {$W$};
\foreach \i/\s in {1/-1,2/1}{
\node[site] (A\i) at (2.1*\s,1.4) {$C_\i$};
\node[site] (B\i) at (3.5*\s,0.3) {$F_\i$};
\draw[thick,sea] (w)--node[above]{$1$}(A\i);
\draw[thick,sea] (w)--node[below]{$1$}(B\i);
\draw[thick,double,double distance=2pt] (A\i)--node[fill=white]{$6,6$}(B\i);
\draw[thick,rust,->] (4.7*\s,0.3)--node[above]{$7$}(B\i);}
\node[site] (v) at (-2.5,-1.45) {$v$};
\node[site] (x) at (2.5,-1.45) {$X$};
\draw[thick,double,double distance=2pt] (w)--node[below left]{$1,1$}(v);
\draw[thick] (w)--node[below right]{$6$}(x);
\draw[thick] (A1)--node[above]{$13$}(A2);
\draw[thick,rust,->] (0,-1.55)--node[right]{$11$}(w);
\end{tikzpicture}

{\small Arrows represent pins. Double lines indicate parallel jobs.}
\end{center}
\begin{lem}\label{Twenty:connection}
At height at most $19$, if both $U,V$ enter $W$, then $S$ must go
to $X$. At LP height $13$ we can give $U,V$ count $18$ each at
$v$ and give $S$ count $52$ at $X$.
\end{lem}
\begin{proof}
If $S$ also enters $W$, the load there is $11+2+6=19$, forcing
all four spokes outward. Each $F_i$ then has eight already, so
cannot take both sixes. Thus each $C_i$ has at least seven, leaving
no place for the thirteen.

For the LP, $C_i$ takes $J$ in 38 rounds and both sixes with
its spoke in 38 rounds. At $F_i$ use 24 rounds with both sixes
and the spoke, 28 rounds with the pin and one six, and 24 rounds
with the pin and the spoke. Choose each six singly 14 times.
Each six now has count $38$ at each endpoint. Each $c_i$ needs
38 occurrences at $W$, and each $f_i$ needs 28.

Write $P$ for the eleven pin at $W$. Use the following rounds.
\begin{center}
\begin{tabular}{rllr}\toprule
Count & Other jobs & Spokes & Load\\\midrule
24 & $S,U,V$ & all four & 12\\
16 & $P,U,V$ & none & 13\\
14 & $P,U$ & $c_1$ & 13\\
14 & $P,V$ & $c_2$ & 13\\
4 & $P,U$ & $f_1$ & 13\\
4 & $P,V$ & $f_2$ & 13\\\bottomrule
\end{tabular}
\end{center}
These counts give exactly the required spokes. Each of $U,V$ occurs
$24+16+14+4=58$ times, and $S$ occurs 24 times. This leaves
the claimed outside counts.
\end{proof}

\subsection{One block forces a capacity of one}\label{Twenty-4}
Take vertices $v,X,Y,A,B$ with a seven pin at $v$ and at $B$.
Add unit jobs $e=vX$, $g=vA$, $f=vB$ and jobs $h=XY$, $L=YA$
of weights seven and thirteen. Add two weight-six jobs $M,N$
between $A,B$. Make two copies of Section~\ref{Twenty-3} between $v$ and $X$.
Their external jobs are $U_i,V_i,S_i$ for $i=1,2$. Only $v$ is
incident to jobs between blocks.
\begin{center}
\begin{tikzpicture}[site/.style={circle,draw=sea,fill=mist,thick,minimum size=7mm},every node/.style={font=\small}]
\foreach \n/\xx/\yy in {v/0/0,X/3/0,Y/5/0,A/5/1.8,B/1.8/1.8}
\node[site] (\n) at (\xx,\yy) {$\n$};
\draw[thick] (v)--node[above]{$1$}(X)--node[above]{$7$}(Y)--node[right]{$13$}(A);
\draw[thick,double,double distance=2pt] (A)--node[above]{$6,6$}(B);
\draw[thick] (v)--node[above left]{$1$}(B);
\draw[thick] (v)--node[below right]{$1$}(A);
\foreach \i/\hh in {1/-1,2/-2}{
\node[fill=mist,draw=sea,rounded corners] (w\i) at (1.5,\hh) {$W_\i$};
\draw[double,double distance=1.5pt,thick] (v) --(w\i);
\draw[thick] (w\i)--(X);}
\draw[rust,thick,->](-1,0)--node[above]{$7$}(v);
\draw[rust,thick,->](1.8,2.7)--node[right]{$7$}(B);
\end{tikzpicture}

{\small Each box stands for a complete connection. Network jobs are omitted.}
\end{center}
Suppose two network jobs of size six enter $v$ at height 19.
Its pin and those jobs give $7+12=19$. Thus all other jobs point
away from $v$. Both $S_i$ must go to $X$ by Lemma~\ref{Twenty:connection}.
Since $B$ has $7+1=8$, it sends at least one six to $A$. With $g$,
vertex $A$ now has at least seven, so $L$ goes to $Y$ and $h$
goes to $X$. This gives $X$ load $1+6+6+7=20$, a contradiction.
\subsection{A surplus of one occurrence}\label{Twenty-5}
Take the following configurations. In the table $P$ denotes the
current seven pin. Write $Z=\{f,U_1,V_1,U_2,V_2\}$. All five members
of $Z$ have unit weight.
\begin{center}
\begin{tabular}{crlr}
\toprule Vertex & Count & Jobs & Load\\\midrule
$B$&24 & $M,N,f$ &13\\
&10 & $P,M$ &13\\
&10 & $P,N$ &13\\
&32 & $P,f$ &8\\\midrule
$A$&34 & $L$ &13\\
&42 & $M,N,g$ &13\\\midrule
$Y$&42 & $L$ &13\\
&34 & $h$ &7\\\midrule
$X$&34 & $S_1,S_2,e$ &13\\
&18 & $h,S_1$ &13\\
&18 & $h,S_2$ &13\\
&6 & $h,e$ &8\\\midrule
$v$&13 & two network jobs and $e$ &13\\
&11 & two network jobs and $g$ &13\\
&29 & $P$ and one network job &13\\
&23 & $P,e,g$ and four members of $Z$ &13\\\bottomrule
\end{tabular}
\end{center}
In the last 23 rounds omit $f$ three times and each of the
other four jobs five times. This specifies one omission per round.
Thus $v$ takes each $U_i,V_i$ exactly 18 times. Also $X$ takes
each $S_i$ exactly 52 times, as required by Lemma~\ref{Twenty:connection}.

\txt{Check of the remaining jobs.}
Each of $M,N$ has counts 34 and 42. The jobs $L,h$ have the same
two counts. The counts at $v$ of $e,g,f$ are $36,34,20$,
respectively. Their opposite counts are $40,42,56$. Each pin has
its required count of 52. Finally $v$ receives
\[
                  2(13+11)+29=77
\]
network occurrences in only 76 rounds.

\txt{The role of the two unit jobs.}
There are 23 rounds in the last row. In three of them the construction
uses all four units from the connections. In each remaining round
it needs exactly three of those four units. Grouping each pair
into an indivisible job of size two would prevent this use of
the available capacity.

\subsection{Closing the network}\label{Twenty-6}
Join two common endpoints by internally disjoint paths of lengths
25, 26 and 26. This gives 77 edges and $2+24+25+25=76$ vertices.
At each vertex place a block, using its $v$ for the network jobs
of weight six. Section~\ref{Twenty-4} shows that height 19 gives room for at most
76 such jobs. All weights are integral, so the optimum is at least 20.

\txt{Network counts at LP height thirteen.}
On each path of length $m$, number the edges $j=0,\ldots,m-1$
from the first common endpoint. Give the earlier endpoint of
edge $j$ count $m+j$ and the later one $76-m-j$.
An interior vertex gets $76-m-(j-1)+m+j=77$.
The common endpoints get $25+26+26=77$ and $27+25+25=77$.
Every individual count is at least 24. At each vertex choose any
two incident network jobs for the 24 double rounds of Section~\ref{Twenty-5}.
Subtract 24 from each of their counts and allocate the remaining
29 occurrences to the single rounds. This completes the LP proof.
The presence of a job of weight thirteen proves equality.

\txt{An integral assignment at height twenty.}
Orient one path toward the first common endpoint and the other
two toward the second. Every $v$ receives at most two network jobs.
Assign all pins to their designated vertices. Send $e$ to $v$,
$g$ to $A$, $f$ to $B$, one of $M,N$ each way, $L$ to $Y$,
and $h,S_1,S_2$ to $X$. Give each $W_i$ its two external units.
The loads at $v,X,Y,A,B$ are at most $20,19,13,7,14$.
Within each connection send all spokes away from $W_i$, split
each pair of sixes evenly, and assign the thirteen to either $C$
vertex. The maximum is $13+6+1=20$. Complete the private
attachments by Section~\ref{Twenty-2}.

\txt{Size and planarity.}
Each block has $5+2\cdot5=15$ main vertices and eight attachments,
hence 47 vertices. It has $7+2\cdot12+8\cdot10=111$ internal jobs.
The totals are $76\cdot47=3572$ and $76\cdot111+77=8513$.
The two common endpoints have degree eleven, counting three network incidences, the pin and seven other jobs at $v$. All other vertices have smaller degree by the lists above. This counts parallel jobs separately.

\txt{Treewidth.} For treewidth use the underlying simple graph.
First ignore parallel copies. Eliminate a vertex of degree at most
two and join its two neighbors if there are two. Inside each pin
remove $a$, then $b$, then $p,d$.
In each connection remove the two $F_i$, then the two $C_i$, then
$W$. Now remove $B,A,Y,X$ in the main block. Each removal has
at most two remaining neighbors after previous additions.
Eliminate the internal vertices of the three network paths in
path order, then their two common endpoints.

To see why this gives treewidth at most two, reverse these steps.
Maintain a tree of bags covering every edge such that bags containing
any fixed vertex form a connected subtree. Attach a new bag containing
the restored vertex and its at most two neighbors to an existing bag
containing these neighbors. Such a bag exists because two neighbors
were joined. With no neighbors choose any bag or start the tree.
All bags have size at most three. The network has a cycle, so its
treewidth is at least two. The same reversal preserves planarity by
drawing each new two-edge path beside the existing edge.

\txt{What the certificate must establish.}
The local tables certify an LP at thirteen because the two counts of every job sum to 76. They need no common ordering of the rows. The forced directions at nineteen and the explicit orientation at twenty establish the integral value separately. The elimination order uses only the distinct adjacencies, whereas the count of jobs uses all parallel copies.
\txt{Comparison.} The gap is larger than $23/15$ by $1/195$ and larger than $75/49$
by $5/637$. It remains short of $5/3$ by $5/39$. A hardness proof
above $3/2$ would have to compare integral optima on two classes
of instances. Here, even after deleting the network, every connection
already needs height at least 19. Indeed, below 19 its pins are
forced and one $C_i$ receives the thirteen. That vertex cannot take
a six. Both sixes must then enter $F_i$, which already receives
seven. This rules out using these connections unchanged as private
parts of an integral YES instance at height thirteen.

\clearpage\section{Replacing a direct job by a terminal construction}\label{new:begin}
We now change the connection. In the example of Section~\ref{ch:Twenty}
the source sends unit jobs directly to $X,A,B$. We retain only the
first two and give $B$ its own obstruction. The distinction matters
for the upper bounds. Appendix~\ref{ch:Depth} uses a direct job to
$B$, while Sections~\ref{new:barrier} and~\ref{new:cap14} do not.
We specify the new construction independently to make the probability
calculations easy to check.

An edge is one job. Its two distinct endpoints are the only eligible
machines. Its positive weight is the same at either endpoint. Sending
the job to an endpoint or, equivalently, orienting the edge towards it
adds the weight to that endpoint's load. Let $\OPT$ denote the least
maximum load over all orientations.

For a trial height $L$, a configuration at $v$ is a subset of its
incident jobs of total weight at most $L$. In the full configuration LP
we choose a probability distribution over the configurations of each
vertex. For each job the sum of its inclusion probabilities at its two
endpoints must be at least one. Denote the minimum feasible height by
$T_{\rm conf}$. Distributions at different vertices need no coupling.

\begin{thm}\label{new:gap}
There is a connected planar multigraph of treewidth two with
$19\,392$ vertices and $45\,889$ jobs, maximum degree nine and
weights in $\{1,2,3,5,6,9,10,11\}$, for which
\[
              T_{\rm conf}=11,\qquad \OPT=17.
\]
\end{thm}

In particular the gap exceeds $20/13$ by $1/143$. The comparison
is between the integral and fractional optima on the same instance.
It yields no approximation hardness for computing an orientation.

\txt{Why the construction works.}
Start with 192 vertices and 193 jobs of weight five between them.
A private construction at each vertex prevents it from taking two
network jobs below height 17. In the LP we can nevertheless give
each vertex an expected $193/192$ such jobs. Two choices make this
possible. First, the terminal vertex of a transfer has its own four
unit jobs, which removes a direct job at the source. Second, one
connection uses this transfer recursively with one input, while the
other uses two inputs and a smaller construction. The proof gives
every configuration explicitly. Section~\ref{new:barrier} explains a limitation
at smaller weight ratios.

\section{Building the instance}
Whenever a construction is used again, its internal vertices and jobs
are fresh. Only the indicated vertices are shared. We call a job of
weight one a unit job.

\subsection{Forcing one job}
A \emph{pin of size $s$ at $v$}, for $s\in\{6,9,10\}$, has four private
vertices $d,p,a,z$. The first edge in the following list is the pin job.
\[
 vd:s,\quad dp:11,\quad pa:6,\quad az:11,\quad
 pz:1,1,2,2,2,3.
\]
A list after an endpoint pair specifies distinct parallel edges.

\begin{lem}\label{new:pin}
Below height 17, the pin job must go to $v$.
\end{lem}
\begin{proof}
If $d$ receives the pin job, the jobs $dp,pa,az$ must go in turn
to $p,a,z$, since each conflicting pair weighs at least 17. Both
$p$ and $z$ then have room for at most five further units. Their six
common jobs weigh eleven in total, a contradiction.
\end{proof}

\subsection{Four spokes}
At a source $v$, create four vertices $C_1,C_2,F_1,F_2$, each joined
to $v$ by one unit job, called a spoke. Add $C_1C_2$ of weight 11.
For each $i$, add two jobs of weight five between $C_i,F_i$ and a pin
of size six at $F_i$.

\begin{lem}\label{new:four}
Below height 17 at least one of the four spokes must go to $v$.
\end{lem}
\begin{proof}
If all four leave $v$, each $F_i$ already has $6+1$ and cannot take
both fives. Each $C_i$ therefore has at least $1+5$, so neither can
take the eleven.
\end{proof}

\subsection{Connections and transfers}
A connection from $v$ to $X$ has a middle vertex $W$, $m$ unit jobs
between $v,W$ called inputs, a pin of size $11-m$ at $W$, and an
output $WX$ of weight five. We attach a further construction at $W$.
We shall use the following two types.
\begin{itemize}
\item Type 2 has $m=2$ and four spokes at $W$.
\item Type 1 has $m=1$ and a transfer with two type 2 connections at $W$.
\end{itemize}

A \emph{transfer at $v$} uses new vertices $X,Y,A,B$ and the jobs
\[
 e=vX:1,\quad f=vA:1,\quad XY:6,\quad YA:11,\quad
 AB:5,5.
\]
At $B$ put a pin of size six and four spokes. Add two connections
from $v$ to $X$. Call $e,f$ and the input jobs of the two connections
the spokes of the transfer at $v$. There is no $vB$ job.

\begin{center}
\begin{tikzpicture}[x=1.18cm,y=.95cm,thick,
 pt/.style={draw=sea,fill=mist,circle,minimum size=7.5mm,inner sep=1pt},
 every edge/.style={draw=ink},every node/.style={font=\small}]
\node[pt] (v) at (0,0) {$v$};
\node[pt] (w) at (1.7,1.3) {$W_1$};
\node[pt] (u) at (1.7,-1.3) {$W_2$};
\node[pt] (x) at (3.4,0) {$X$};
\node[pt] (y) at (5.1,0) {$Y$};
\node[pt] (a) at (6.8,0) {$A$};
\node[pt] (b) at (8.5,0) {$B$};
\draw (v)--node[above left]{$1$}(w)--node[above right]{$5$}(x);
\draw[double,double distance=2pt] (v)--node[below left]{$1,1$}(u);
\draw (u)--node[below right]{$5$}(x);
\draw (v)--node[above]{$1$}(x)--node[above]{$6$}(y)--node[above]{$11$}(a);
\draw[double,double distance=2pt] (a)--node[above]{$5,5$}(b);
\draw (v) .. controls (0,-3.1) and (6.8,-3.1) .. node[below]{$1$}(a);
\node[anchor=west,text=sea] at (3.1,1.3) {pin 10 and a transfer at $W_1$};
\node[anchor=west,text=sea,align=left] at (3.1,-1.12) {pin 9 and four\\spokes at $W_2$};
\node[text=sea,align=center] at (8.6,1.1) {pin 6 and\\four spokes};
\end{tikzpicture}

{\small The outer transfer. Double lines indicate pairs of jobs.
The transfer at $W_1$ has two type 2 connections.}
\end{center}

\begin{lem}\label{new:transfer}
Below height 17, if all inputs of a connection leave its source, its
output must go to $X$. At least one spoke of each transfer must go
to its source.
\end{lem}
\begin{proof}
For a type 2 connection, taking the output at $W$ would give it load
$(11-m)+m+5=16$ before its four spokes. This contradicts
Lemma~\ref{new:four}. Now consider a transfer with two type 2
connections and suppose all its spokes leave its source. Both outputs
go to $X$. Together with $e$ this gives $X$ load 11. Thus $XY$ goes
to $Y$ and $YA$ to $A$. With $f$, vertex $A$ now has load 12, so
both fives go to $B$. Its pin brings the load to 16, contradicting
Lemma~\ref{new:four} at $B$.

This proves the assertion needed at the middle vertex of a type 1
connection. Its load without its own transfer would again be
$(11-m)+m+5=16$ if it took all inputs and the output. The transfer
just analyzed rules this out. The same argument at $X,Y,A,B$ now
applies to a transfer with one connection of each type.
\end{proof}

\subsection{The network and the integral optimum}
Join two common endpoints by three internally disjoint paths of lengths
64, 64 and 65, counting edges. All network jobs weigh five. There are
$2+63+63+64=192$ network vertices. At each such $v$ put a pin of
size six and an outer transfer with one connection of each type.
If the height were below 17, some $v$ would receive at least two of
the 193 network jobs. Its pin and these jobs weigh 16. This contradicts
Lemma~\ref{new:transfer}.

For the converse, orient the first path towards the first common
endpoint and the other two towards the second. Each network vertex
receives at most two network jobs. Give all pins to their designated
vertices. Inside each pin send $dp,pa,az$ to $d,p,a$, respectively,
and all six parallel jobs to $z$. In every transfer give $e$ to the
source, $f$ to $A$, $XY$ to $X$ and $YA$ to $Y$. Split the $AB$ pair
evenly. Send all inputs to their middle vertex and all outputs to $X$.
In every four-spoke construction send all spokes away from their source,
split each pair of fives evenly and assign the eleven to $C_1$.
The largest loads are $6+10+1=17$ at a network vertex and
$11+5+1=17$ at $C_1$. Each $X$ gets $6+5+5=16$. The middle vertices
get $11$ or $11+1$, and $A,B,Y,F_i$ get $6,11,11,12$ respectively.
This proves $\OPT=17$.

\section{An exact certificate at height eleven}
A round denotes probability $1/384$. A count is the number of rounds
in which a particular job is included. Each vertex receives 384 rounds,
which are independent of the order of rounds at every other vertex.
We use exactly complementary counts on every edge.

\subsection{Pins and four spokes}
For a pin use 120 rounds at $d$ with $vd$ and 264 with $dp$.
At $p$ use 120 rounds with $dp$ alone. The other 264 contain $pa$
and a subset of weight five from the bundle. Write the bundle as
$u_1,u_2$ of weight one, $t_1,t_2,t_3$ of weight two and $r$ of weight
three. Use the following subsets.
\[
\begin{array}{llr}\toprule
\text{Subset}&\text{Choices}&\text{Rounds per choice}\\\midrule
\{r,u_1,u_2\}& &48\\
\{r,t_i\}&1\le i\le3&24\\
\{u_j\}\cup\{t_k:k\ne i\}&1\le i\le3,\ 1\le j\le2&24\\\bottomrule
\end{array}
\]
Each unit occurs $48+3\cdot24=120$ times, each two occurs
$24+4\cdot24=120$ times, and the three occurs $48+3\cdot24=120$
times. At $a$ take $pa$ in 120 rounds and $az$ in 264. At $z$ take
$az$ in 120 and the full bundle in 264. Thus the intended vertex must
use its pin in 264 rounds.

At each $C_i$ take the eleven in 192 rounds and both fives with the
spoke in 192. At $F_i$ use the following rounds.
\[
\begin{array}{lr}\toprule
\text{Configuration}&\text{Rounds}\\\midrule
\text{Both fives and the spoke}&120\\
\text{Pin and first five}&72\\
\text{Pin and second five}&72\\
\text{Pin and spoke}&120\\\bottomrule
\end{array}
\]
Every five occurs 192 times at each end. In the order $C_1,C_2,F_1,F_2$
the counts required at the source are $(192,192,144,144)$.

\subsection{The two ends of a transfer}
Use the following rows for both kinds of transfer. Denote the two
outputs by $L,R$, the $AB$ jobs by $M,N$, and the pin at $B$ by $P$.
Write $s_1,\ldots,s_4$ for the four spokes at $B$ in the order above.
\[
\begin{array}{clrl}\toprule
\text{Vertex}&\text{Configuration}&\text{Rounds}&\text{Load}\\\midrule
B&P,s_1,s_2,s_3,s_4&138&10\\
 &P,M\text{ or }P,N&63\text{ each}&11\\
 &M,N,s_i\quad(i=1,2,3,4)&54,54,6,6&11\\\midrule
A&YA&183&11\\
 &M,N,f&201&11\\\midrule
Y&YA&201&11\\
 &XY&183&6\\\midrule
X&L,R,e&183&11\\
 &XY,L\text{ or }XY,R&81\text{ each}&11\\
 &XY,e&39&7\\\bottomrule
\end{array}
\]
For example, at $B$ each five occurs $63+120=183$ times, and the
spokes receive $138+(54,54,6,6)$ componentwise. At $X$ each output
occurs $183+81=264$ times. The source must therefore take $e,f$ in
$384-222=162$ and $384-201=183$ rounds, respectively. Each middle
vertex must take its output 120 times.

\subsection{Middle vertices}
For type 2 let $U,V$ be the inputs and $P$ the pin at $W$. In the
120 rounds with the output take both inputs and all four spokes,
of total load $5+2+4=11$. In the other rounds take $P$ and the
following pairs:
\[
\begin{array}{c|rrrrr}
\text{Pair}&U,V&U,s_1&V,s_2&U,s_3&V,s_4\\\hline
\text{Rounds}&72&72&72&24&24
\end{array}
\]
Each input has count $120+72+72+24=288$, so its source takes it
96 times. The spoke counts at $W$ are the required four counts.

For type 1 call the input $U$. The transfer at $W$ requires counts
$162,183$ on its direct spokes $e',f'$ and 96 on each of its four
inputs $Z_1,\ldots,Z_4$ by the preceding calculation.
In 120 rounds take the output, $U,e',f'$ and three of the $Z_i$,
omitting each $Z_i$ in 30 rounds. This gives load 11. In the other
264 rounds take the pin of size ten and exactly one unit job as displayed below.
\[
\begin{array}{c|rrrrrrr}
\text{Job}&U&e'&f'&Z_1&Z_2&Z_3&Z_4\\\hline
\text{Rounds}&135&42&63&6&6&6&6
\end{array}
\]
This realizes every count of the inner transfer. The outer source
takes $U$ in $384-120-135=129$ rounds. Its five spoke counts, in the
order $e,f,U,V,Z$ with $V,Z$ the type 2 inputs, are therefore
\[
                         (162,183,129,96,96).
\]

\subsection{Distributing the network jobs}
Read each path from the first common endpoint to the second. For
the paths of lengths $64,64,65$ use starting counts $128,128,130$.
On edge $j$, beginning with $j=0$, give its earlier endpoint the
starting count plus $2j$ and its later endpoint the complement to 384.
At an internal vertex the sum is $384+2=386$. At the first common
endpoint it is $128+128+130=386$, and at the second it is
$130+130+126=386$. Every individual count is at least 120.

At a network vertex choose any two distinct incident network jobs
$J,K$. Take both in 120 rounds, with $e$ in 44, $f$ in 65 and $U$
in 11 of those rounds. Supply all remaining network counts singly
with the pin of size six. This takes $386-240=146$ rounds. In the
last $384-120-146=118$ rounds include the pin and $e,f,U$, adding
both $V,Z$ in 96 of the rounds. The maxima in the three groups are
$5+5+1$, $6+5$ and $6+5$. The pin occurs $146+118=264$ times and
the spoke counts are exactly as required. This completes the LP.
A job of weight 11 excludes any smaller trial height.

\subsection{Size and treewidth}
One pin adds four vertices and ten edges. A four-spoke construction
adds $4+2\cdot4=12$ vertices and $4+1+4+20=29$ edges.
A type 2 connection adds $1+4+12=17$ vertices and $3+10+29=42$
edges. Excluding its connections, a transfer adds $4+4+12=20$
vertices and $6+10+29=45$ edges. Hence a type 1 connection adds
$1+4+20+2\cdot17=59$ vertices and $2+10+45+2\cdot42=141$ edges.
Each network vertex with its private attachments accounts for
$1+4+20+59+17=101$ vertices and $10+45+141+42=238$ private edges.
The totals are $192\cdot101$ and $192\cdot238+193$. A common
endpoint has degree $3+1+5=9$, and a type 1 middle vertex has
degree $1+1+1+6=9$. No other vertex has higher degree.

Ignore parallel edges for treewidth. Eliminate a vertex with at most
two remaining neighbors, connecting its two neighbors if there are
two. Within a pin eliminate $a,z,p,d$, and within four spokes then
eliminate the $F_i$ followed by the $C_i$. In a transfer first
eliminate the constructions at its middle vertices from the inside
out. Eliminating each middle vertex then only joins $v$ to $X$.
After the private attachments at $B$ are removed, eliminate $B,A,Y,X$
in that order. Eliminate the path interiors in order and finally the
common endpoints. Reversing this order gives a tree decomposition. To do so,
add a bag containing each restored vertex and its remaining neighbors
at a bag already containing those neighbors. The fill edge ensures
such a bag for two neighbors. This yields width at most two, and
a cycle rules out width one. The reverse order also gives a planar
drawing, since a restored vertex with two neighbors can be placed
along their edge. Delete fill edges afterwards and draw parallel
copies close together. This proves Theorem~\ref{new:gap}.

\clearpage\section{A sharp bound for repeated transfers}\label{new:barrier}
Can a deeper version of this construction give a larger gap? We answer
this question for the following family. Scale the unit job to one.
Choose a real $b\ge1$ and put
\[
              h=b+1,\qquad T=2b+1,\qquad R=T+h.
\]
Replace the weights $5,6,11$ in the network, four spokes, transfers and
pin interiors by $b,h,T$, respectively. The pin at a network vertex,
at $B$ or at $F_i$ has size $h$. In each pin replace the six parallel
jobs by any positive bundle of total weight at most $T$ that cannot be
partitioned into two sets both of weight strictly below $h$.
Each connection may use its own integer $1\le m\le b$ and has a pin
of size $T-m$ at its middle vertex.

A construction is either four spokes or a transfer. In a transfer
put any construction at each middle vertex and at $B$, always using
fresh internal vertices. Every branch ends after finitely many steps.
The spokes of a transfer still consist of $e,f$ and the inputs of
its two connections. Put one construction at each vertex of any
nonempty loopless network. This includes the example above.

\begin{thm}\label{new:cap}
Every instance in this family has $\OPT/T_{\rm conf}\le17/11$.
For general pin bundles the proof includes a small exact enumeration.
For bundles of equal jobs the proof needs no computation.
\end{thm}
The theorem does not impose a bound on arbitrary Graph Balancing
instances. Its sharpness follows from Theorem~\ref{new:gap}.

\subsection{The integral value}
Let $D$ be the smallest possible maximum indegree of the network alone.
Then
\begin{equation}\label{new:int}
 \OPT=\begin{cases}
 T+b,&D\le1,\\
 \max\{R,Db\},&D\ge2.
 \end{cases}
\end{equation}
Indeed, every branch ends in four spokes. Below $T+b$, the $C_i$
receiving $T$ cannot take either $b$, so its $F_i$ must take both
and its pin, totaling $h+2b=T+b$. Pins are forced below $R$ since
their size is at least $h$ and the bundle cannot split below $h$.
For $D\ge2$, a source taking two network jobs has at least $T+b$,
so below $R$ all its spokes must leave. The proofs of
Lemmas~\ref{new:four} and~\ref{new:transfer} apply from the bottom
up, giving a contradiction. In particular at a middle vertex
$(T-m)+m+b=T+b$, and at $B$ the pin and two jobs of size $b$ have
the same total.

For the upper bound orient the network with maximum indegree $D$.
If $D\le1$, keep all pins and make each construction take one spoke
at its source. For four spokes take the spoke to $C_1$ at the source,
give $T$ to $C_1$ and split both pairs evenly. For a transfer take $e$
at the source and use the orientation in the proof of Theorem~\ref{new:gap}
on its remaining jobs. Each $W$ and $B$ then has load $T$ before
its own construction and takes one further unit. All loads are at most
$T+b$ since $b\ge1$. If $D\ge2$, release only the network pins at
height $R$ by giving $vd$ to $d$, $dp,pa$ to $p$, $az$ to $a$ and
the entire bundle to $z$. Now send all spokes away from each network
vertex. This increases the load at $X$ or $C_1$ by just one from
$T+b$ to $R$. All other private constructions keep the preceding
orientation. This proves~\eqref{new:int}.

Write $L=T_{\rm conf}$. Clearly $L\ge T$. Also $L\ge Db$, since
otherwise the configuration LP would assign the network jobs
fractionally to $D-1$ slots per vertex. Hall's condition follows by
summing the fractional assignments of any subset of jobs over its
neighboring slots. A matching would give an orientation contradicting
the definition of $D$. This argument is needed only for $D\ge1$.
For $D\le1$ the ratio is below $3/2$. For $b\ge5$ we have
$R/T\le17/11$. Hence it remains to exclude
\[
 D\ge2,\qquad 1\le b<5,\qquad
 L=T+\eta<11R/17,\qquad 0\le\eta<(5-b)/17.
\]
In particular $b+\eta<5$, $h+\eta<6$ and $\eta<1$.

\subsection{The pin count}
Measure probabilities in 13 rounds, allowing real counts. Assume
complementary counts on every edge. Excess coverage can be removed
by deleting jobs from some configurations, splitting their probability
if needed. This cannot increase a load.

\begin{lem}\label{new:pin9}
At its designated vertex each pin has count at least nine.
\end{lem}
\begin{proof}
For any partition of its bundle, exactly one side has weight at least
$h$. This side is called winning. The other, losing, has weight at most
$b$. A job whose addition changes some losing set into a winning set
is called pivotal. It has weight at least $h-b=1$. The decision depends
only on the pivotal jobs, since removing a nonpivotal job never changes
it. We use auxiliary weights on the pivotal jobs of positive total
$M\le9$ such that every losing subset has auxiliary weight at most
$(M-1)/2$. For an equal bundle use weight one per pivotal job.
Indeed there must be an odd number of jobs, each is pivotal, and the
total number is below eleven. For arbitrary bundles the last subsection
proves the auxiliary assertion independently.

Let $\gamma$ be the count of $vd$ at $d$ and $y$ the count of $pa$
at $p$. As $T+h>L$, the count of $dp$ at $p$ is at least $\gamma$,
$y\le13-\gamma$, and the count of $az$ at $z$ is at least $13-y$.
A $T$ job excludes all pivotal jobs. With $pa$ at $p$ the remaining
actual capacity is $b+\eta<h$. Hence counting auxiliary weight at
$p$ and $z$ gives
\[
 13M\le(13-\gamma-y)M+y(M-1)/2+yM
       \le (13-\gamma)M(1+4/9).
\]
It follows that $\gamma\le4$, as required.
\end{proof}

\subsection{The induction}
For any construction denote the individual spoke counts at its source
by $z_i$ and put
\[
             C=\sum_i z_i,\qquad E=\sum_i (z_i-4)_+,
 \qquad u_+=\max\{u,0\}.
\]
Here $C$ counts all spoke occurrences. The quantity $E$ counts those
that cannot all be accommodated in four rounds, even if every spoke
can be used in each such round.

For four spokes, let $p_i$ count the $T$ job at $C_i$.
The corresponding spoke costs at least $p_i$ at the source.
The two $b$ jobs at $F_i$ have total count at least $2p_i$.
At most eight of these occurrences can be in rounds without the
pin. Every remaining occurrence excludes the spoke and the other
$b$ job, since $h+b=T$, $\eta<1$ and $b\ge1$. Thus
\[
       C\ge3(p_1+p_2)-16=23,\qquad E\ge23-16=7.
\]
If $b\le1+\eta$, only $m=1$ is possible. At the source of a terminal
four-spoke construction the pin leaves room for at most one unit,
since $b+\eta\le1+2\eta<2$ and $T-m\ge h$.
Without the pin at most three units fit, since
$L\le3+3\eta<4$. Thus $C\le9+4\cdot3=21$, a contradiction.
Assume henceforth $b>1+\eta$. No configuration contains three
jobs of weight $b$.

\txt{What we prove.}
For every construction we shall prove
\begin{equation}\label{new:CE}
                          C\ge23,\qquad E>4.
\end{equation}
For a connection let $q$ count its output at $W$, put
$\lambda=4-q$, and let $c$ be the sum of input counts at the
external source. We shall prove
\begin{equation}\label{new:c}
\begin{array}{ll}
 c\ge4m+3-(m-1)\lambda,&0\le\lambda\le3/2,\\
 c\ge19-m\lambda,&\lambda<0.
\end{array}
\end{equation}
We need no estimate beyond $c\ge0$ for $\lambda>3/2$.
The induction first handles four spokes, then connections with
already treated constructions at $W$, then transfers with already
treated connections and a treated construction at $B$.

\txt{Consequence at a pinned source.}
If~\eqref{new:CE} holds at a vertex with an $h$ pin, the total
count $n$ of additional jobs of weight $b$ is at most 13.
Indeed let $x$ count rounds with two such jobs. In $13-n+x$
rounds there is no such job. In the $n-2x$ single rounds at most
$4-x$ lack the pin, and a single with the pin excludes every spoke.
A double excludes the pin and leaves at most one unit place since
$L-2b=1+\eta<2$. Thus outside double rounds each spoke occurs
at most $17-n$ times. If $n>13$ this is less than four, so
$E\le x\le4$, a contradiction.

\txt{The connection step.}
The middle vertex has input count $13m-c$ and spoke count $C$.
The pin allows at most $m$ units. If $b\le m+\eta$, then
$L\le2m+1+3\eta<2m+2$ and $h+\eta<m+2$.
Without the pin at most $2m+1$ units fit, or $m+1$ with the output.
With pin and output at most zero units fit. Thus in every round the
number of unit places is at most
\[
 m+(m+1)\mathbf{1}_{\{\text{pin absent}\}}
       -m\mathbf{1}_{\{\text{output present}\}}.
\]
Consequently $c\ge C-4-m\lambda\ge19-m\lambda$. This proves
both claims for $m\le3$, as $16-4m\ge4>3/2$. For $m=4$ and
$\lambda\ge0$ it also suffices if $C\ge 51/2$, the stronger bound
we shall prove for every transfer. For four spokes and $m=4$, the
round with neither pin nor output has at most eight unit jobs
available. With output only there are at most five places. Thus the
bound $4+4\mathbf{1}_{\{\text{pin absent}\}}-
3\mathbf{1}_{\{\text{output present}\}}$ is valid in all four cases,
including simultaneous presence. It gives $c\ge19-3\lambda$.

Now suppose $b>m+\eta$. The output and pin are disjoint, so $q\le4$.
For a selected group of $d$ spokes of total count $Z$ at $W$, counting
the inputs and only these spokes gives
\begin{equation}\label{new:pick}
              c\ge Z-q(5-m)-\lambda d .
\end{equation}
Indeed, the output leaves at most five unit places, while in each
remaining round without the pin at most $m+d$ jobs are available.
There are at most $4-q=\lambda$ such rounds. For four spokes select
all four to get $c\ge23-(4-\lambda)(5-m)-4\lambda
=4m+3-(m-1)\lambda$.
For a transfer at $W$ we derive the needed estimate below from
its two direct spokes and its two input groups.

\txt{The transfer step and the selected groups.}
Let $q_i,\lambda_i,c_i,m_i$ refer to the two connections of the transfer,
for $i=1,2$. Let $p$ count $YA$ at $A$. At $B$ both $b$ jobs together
have count at least $2p$ and by the pinned-source consequence at most
13. Hence $p\le13/2$. At $X$ the $XY$ count is at least $13-p$.
With $XY$ present at most one of the outputs and $e$ together can
be taken, since $h+b+1>L$. Counting the two outputs first, then
the two outputs and $e$, gives
\[
 26-q_1-q_2\le13+p,\qquad
 z_e\ge26-q_1-q_2-2p.
\]
Indeed at most $13+2p$ occurrences of the three jobs can be taken.
Since $z_f\ge p$, we have
\begin{equation}\label{new:direct}
 \lambda_1+\lambda_2\le3/2,\qquad
 z_e+z_f\ge23/2+\lambda_1+\lambda_2 .
\end{equation}

For $0\le u\le3/2$ we claim
\begin{equation}\label{new:optional}
 \sum_{i=1}^2 \left[\lambda_i+(c_i-m_i u)_+\right]\ge14-2u.
\end{equation}
When $0\le\lambda_i\le3/2$, the summand is at least
$4m_i+3-(m_i-2)\lambda_i-m_i u\ge7-u$, by substitution for
$m_i=1,2,3,4$. For $\lambda_i<0$ it is at least
$19-(m_i-1)\lambda_i-m_i u\ge19-4u$. If some $\lambda_i>3/2$,
the other is negative by~\eqref{new:direct}. Their contributions
then sum to at least $3/2+19-4u\ge14-2u$. This proves the claim.

Taking $u=0$ yields $C\ge23/2+14=51/2$. To bound $E$, use the two
direct spokes and the positive parts of the input group excesses to obtain
\[
 E\ge 7/2+\sum_{i=1}^2[\lambda_i+(c_i-4m_i)_+].
\]
Every summand is at least one. For $\lambda_i\ge1$ this is immediate.
For $0\le\lambda_i<1$, use $\lambda_i+3-(m_i-1)\lambda_i\ge1$.
For $\lambda_i<0$, use $19-4m_i-(m_i-1)\lambda_i\ge3$.
Thus $E\ge11/2$.

Finally suppose this transfer is used at the middle vertex of a
connection with $b>m+\eta$ and $0\le\lambda\le3/2$.
In~\eqref{new:pick} select $e,f$ and precisely those entire input
groups for which $c_i-m_i\lambda>0$. By~\eqref{new:direct}
and~\eqref{new:optional} with $u=\lambda$ we obtain
\[
 c\ge23/2+14-2\lambda-2\lambda-(4-\lambda)(5-m)
   =4m+11/2-(m-1)\lambda.
\]
This completes the induction. In particular the network job counts
at each vertex total at most 13. Hall's condition now gives a matching
to one slot per network vertex, contradicting $D\ge2$.

\subsection{The finite check for general bundles}
The pivotal weights in the pin proof have total strictly less than
eleven. For each subset the signed difference between the winning
side and the other side is at least one. Group two jobs together
when exchanging them preserves all decisions. This is an equivalence
relation, since two transpositions through a third index generate
the transposition of the first two. Average the weights over
permutations within the groups. All margin inequalities survive,
as does the total. The averaged weights of distinct groups differ
by at least one, since some exchange changes a signed difference
from at least one to at most minus one. Write the increasing group
weights as $w_i$ and their multiplicities as $n_i$. Hence
$w_1\ge1$, $w_{i+1}\ge w_i+1$ and $\sum i n_i\le10$.
In particular there are at most four groups.

We enumerate each multiplicity vector. The separation inequalities
and $\sum n_i w_i\le11$ define a simplex. Its vertices are the
baseline $w_i=i$ and the points obtained by increasing a suffix
uniformly until the total is eleven. This follows by using the
nonnegative successive excess increments as variables. For every
subset vector $a$ up to complementation put $l_i=2a_i-n_i$.
Branch on $l\cdot w\ge1$ and $-l\cdot w\ge1$. Cutting a convex
hull by a half-space retains the allowed points and adds intersections
of crossing segments with the boundary. This suffices since each
new vertex lies on an old edge. Discard empty hulls and those whose
minimum total is at least eleven. For all surviving regions the
following exact enumeration gives minimum totals $1,3,5,7,9$ with
case counts $1,2,4,9,15$, respectively. Using a minimizing vector
preserves the signs and proves the auxiliary assertion. This completes
Theorem~\ref{new:cap}.

\begingroup\footnotesize
\begin{verbatim}
from fractions import Fraction as F
from collections import Counter
from itertools import product

def dot(x, y):
    return sum(a*b for a,b in zip(x,y))

def intersect(v,w,A,B):
    # A and B have opposite signs and are the affine slacks at v and w.
    return tuple((B*x-A*y)/(B-A) for x,y in zip(v,w))

def clip(V,l):
    vals = {v: dot(v,l)-1 for v in V}
    S = {v for v in V if vals[v]>=0}
    for v in V:
        if vals[v]>0:
            for w in V:
                if vals[w]<0:
                    u=intersect(v,w,vals[v],vals[w])
                    assert dot(u,l)==1
                    S.add(u)
    return S

def decide(V,rows,m,original):
    if not V or min(dot(m,v) for v in V)>=11:
        return []
    for i,l in enumerate(rows):
        if all(dot(x,l)>=1 for x in V) or all(dot(x,l)<=-1 for x in V):
            continue
        L=rows[i+1:]
        return (decide(clip(V,l),L,m,original)+
                decide(clip(V,tuple(-z for z in l)),L,m,original))
    best=min(V,key=lambda v:dot(m,v))
    assert all(abs(dot(best,l))>=1 for l in original)
    assert all(v>=1 for v in best)
    assert all(y-x>=1 for x,y in zip(best,best[1:]))
    assert dot(m,best)<=9
    return [dot(m,best)]

def bundles():
    cnt=Counter()
    for n in range(1,5):
        for m in product(*(range(1,10//j+1) for j in range(1,n+1))):
            b=tuple(map(F,range(1,n+1)))
            r=11-dot(m,b)
            if r<=0:
                continue
            V={b}
            for i in range(n):
                V.add(tuple(b[j]+(j>=i)*r/sum(m[i:]) for j in range(n)))
            rows=[]
            for a in product(*(range(j+1) for j in m)):
                l=tuple(2*x-y for x,y in zip(a,m))
                if l>=tuple(-z for z in l):
                    rows.append(l)
            rows.sort(key=lambda t:(abs(dot(b,t)),sum(abs(z) for z in t)))
            cnt.update(decide(V,rows,m,rows))
    assert cnt=={1:1,3:2,5:4,7:9,9:15}
    print('Minimum totals and case counts:',[(int(x),cnt[x]) for x in sorted(cnt)])

bundles()
\end{verbatim}
\endgroup
\clearpage\section{A larger gap with a different pin}\label{new:fourteen}
The previous upper bound identifies a restriction worth changing.
It uses the fact that a single bundle lies between the two private
vertices of each pin. We replace this part by a triangle with four
spokes at each of its three vertices. The change allows the pin job
to be absent slightly more often at its designated vertex in the LP,
while leaving the integral implication intact.

\begin{thm}\label{new:best}
There is a connected planar multigraph of treewidth two with
$343\,006$ vertices and $733\,893$ jobs, maximum degree seven and
maximum edge multiplicity five, such that
\[
                  T_{\rm conf}=9,\qquad \OPT=14.
\]
The weights are in $\{1,2,3,4,5,8,9\}$ and every job has exactly two
distinct eligible endpoints.
\end{thm}
The gap is $14/9=1.555\ldots$, exceeding $17/11$ by $1/99$.
The construction is explicit. No search or assumption on a solver
is used in the proof.

\subsection{Two mutually recursive constructions}
In this section the weights of the network jobs, the pins at the
network vertices and the largest jobs are $4,5,9$, respectively.
A pin of level $j$ has a designated vertex $v$ and a pin job $vd$
of weight $s\in\{5,8\}$. Every pin also has a job $dp$ of weight
nine and its own private vertices.

\txt{Level zero.}
Add $p\ell$ of weight five, $\ell z$ of weight nine and five parallel
bundle jobs between $p,z$ of weights $1,1,2,2,3$. Thus there are
five jobs in the bundle, with at most two of any one weight.

Below height 14 the job $vd$ must go to $v$. Otherwise $dp$ goes
to $p$, $p\ell$ to $\ell$ and $\ell z$ to $z$. This leaves at most
four units at $p$ and four at $z$ for a bundle weighing nine.

\txt{Four spokes of level $j$.}
Once pins of level $j$ have been defined, attach to a source four
unit spokes to $C_1,C_2,F_1,F_2$, a job of weight nine between
$C_1,C_2$ and two jobs of weight four between $C_i,F_i$ for each
$i$. Give each $F_i$ a pin of size five and level $j$.
If those pins are forced below 14, at least one spoke goes to
the source. Otherwise $5+1+4+4=14$ forces a four to each $C_i$,
leaving no endpoint for the nine since $1+4+9=14$.

\txt{Level $j+1$.}
Keep $vd,dp$ as specified above. In place of the old bundle and
the two jobs through $\ell$, add new vertices $z_1,z_2$, jobs
$pz_1,pz_2$ of weight four and $z_1z_2$ of weight nine.
Put four spokes of level $j$ at $p$ and four spokes of level zero
at each $z_i$.

\begin{center}
\begin{tikzpicture}[x=1.25cm,y=1cm,thick,
 pt/.style={draw=sea,fill=mist,circle,minimum size=7.6mm,inner sep=1pt},
 every node/.style={font=\small}]
\node[pt] (v) at (0,0) {$v$};
\node[pt] (d) at (1.7,0) {$d$};
\node[pt] (p) at (3.4,0) {$p$};
\node[pt] (l) at (5.4,1.15) {$z_1$};
\node[pt] (r) at (5.4,-1.15) {$z_2$};
\draw (v)--node[above]{$s$}(d)--node[above]{$9$}(p);
\draw (p)--node[above left]{$4$}(l)--node[right]{$9$}(r)--node[below left]{$4$}(p);
\node[anchor=west,text=sea] at (5.85,1.15) {four spokes, level 0};
\node[anchor=west,text=sea] at (5.85,-1.15) {four spokes, level 0};
\node[text=sea] at (2.9,-1.15) {four spokes, level $j$};
\end{tikzpicture}

{\small The pin of level $j+1$. Only the four spokes at $p$ use
the preceding level.}
\end{center}

If $vd$ goes to $d$, the nine goes to $p$. At least one unit enters
$p$ by the spoke property, so neither four can go there. Each $z_i$
then has at least $4+1$, making the last nine impossible to place.
This proves by induction that every pin is forced below 14.

\subsection{Why the LP improves}
Define absence probabilities
\[
 \alpha_0=4/13,\qquad \alpha_1=29/91,\qquad
 \alpha_2=207/637,\qquad \alpha_3=21/64.
\]
The first two transitions use $\alpha_{j+1}=(1+4\alpha_j)/7$.
For the third we use $21/64<1465/4459=(1+4\alpha_2)/7$ to keep
the network counts simple.

\begin{lem}\label{new:recur}
At height nine the pin of level $j\in\{0,1,2,3\}$ admits local
distributions realizing count $1-\alpha_j$ at $v$ on its pin job.
The four spokes of that level require at their source the respective
marginals
\[
           (1/2,1/2,1-2\alpha_j,1-2\alpha_j).
\]
Every internal job has total marginal one.
\end{lem}
\begin{proof}
At $d$ take the pin with probability $\alpha_j$ and $dp$ otherwise.
At $p$ take $dp$ alone with probability $\alpha_j$.

For level zero use 13 equally likely rounds. In the nine remaining
rounds at $p$ take $p\ell$ and a weight-four subset. Name the unit
jobs $u,t$, the twos $b,c$ and the three $r$. Use
\[
\begin{array}{c|ccccc}
\text{Subset}&r,u&r,t&b,c&b,u,t&c,u,t\\\hline
\text{Rounds}&2&2&3&1&1
\end{array}
\]
Each job occurs four times. At $\ell$ take $p\ell$ four times and
$\ell z$ nine times. At $z$ take $\ell z$ four times and all the
bundle jobs nine times. This proves the base assertion.

For four spokes of level $j$, abbreviate $a=\alpha_j$. Each $C_i$
takes the nine half the time and both fours with the spoke otherwise.
Each $F_i$ uses
\[
\begin{array}{ll}\toprule
\text{Configuration}&\text{Probability}\\\midrule
\text{Both fours and its spoke}&a\\
\text{Pin and first four}&1/2-a\\
\text{Pin and second four}&1/2-a\\
\text{Pin and spoke}&a\\\bottomrule
\end{array}
\]
Every four is taken with probability $1/2$ at each endpoint, the pin
has probability $1-a$ and the spoke has probability $2a$ at $F_i$.
This proves the stated requirements at the source.

Now put $a=\alpha_j$ and $b'=\alpha_{j+1}$ in a new pin.
At each $z_i$ take the nine with probability $1/2$. In all remaining
rounds take the four and both $C$ spokes of the level-zero construction.
Also take both $F$ spokes on a submass $1-2\alpha_0\le1/2$.
All these jobs fit since $4+4\le9$.

At $p$ the nine has probability $b'$. Take both fours with probability
$b'$ and each four singly with probability $1/2-b'$. These probabilities
sum to one including the nine and give each four probability $1/2$.
The single-four rounds have mass $1-2b'$ and can take all four
spokes. The double-four rounds have just one free unit. To complete
the desired counts we need from these rounds
\[
       2b'-1/2,\quad 2b'-1/2,\quad 2b'-2a,\quad 2b'-2a .
\]
They are nonnegative, and their sum $8b'-1-4a$ is at most $b'$
precisely when $7b'\le1+4a$. Allocate disjoint portions of the
double-four rounds to these occurrences, leaving the remaining
rounds without a spoke. This proves the induction.
\end{proof}

\subsection{The network and integral optimum}
Use three internally disjoint paths of 45 edges between two common
endpoints, called junctions. The network has $2+3\cdot44=134$
vertices and 135 edges of weight four. At every vertex $v$ give a
level-three pin of size five. At a vertex of network degree two add
a transfer on $v,X,Y,A,B$ with jobs
\[
 e=vX:1,\quad f=vA:1,\quad XY:5,\quad YA:9,\quad
 AB:4,4 .
\]
Give $B$ a level-three pin of size five and four level-three spokes.
There are two middle vertices $W_1,W_2$. Each has one unit input
$U_i=vW_i$, one output $S_i=W_iX$ of weight four, a level-three pin
of size eight and four level-three spokes. This time both connections
have just one input.

At a junction save one incidence by using only three spokes.
Start with four level-three spokes, remove the spoke $vF_2$, and give
$F_2$ a private group of four level-three spokes, keeping its pin.
At least one of the three remaining spokes must enter $v$ below 14.
Indeed if all three leave, the private group supplies a unit at
$F_2$ and the four-spoke argument applies. The junction therefore
has degree $3+1+3=7$.

Below height 14 some $v$ would receive at least two network jobs.
Its pin and the two jobs weigh 13. At a junction this
contradicts the three-spoke property. At a degree-two vertex
all of $e,f,U_1,U_2$ must leave it.
Neither middle vertex can then take its output, since
$8+1+4+1=14$ with a compulsory spoke. Thus $X$ has at least
$4+4+1=9$, forcing $XY$ to $Y$ and $YA$ to $A$. With $f$ this
sends both fours to $B$, where $5+4+4+1=14$ gives a contradiction.

For a matching upper bound, direct one path towards the first
endpoint and two towards the second. Give each pin job to its
designated vertex and each $dp$ to $d$. In a level-zero pin send
$p\ell$ to $p$, $\ell z$ to $\ell$ and the bundle to $z$.
In a higher pin give both fours to $p$ and the nine to $z_1$.
Within every group of four spokes send the spokes away from the
source, split each pair of fours evenly and send the nine to $C_1$.
This gives load $9+4+1=14$ there. In the transfer send $e$ to $v$,
$f$ to $A$, $XY$ to $X$, $YA$ to $Y$, and split the $AB$ pair.
Send both inputs to their middle vertices and both outputs to $X$.
Then $v$ has load at most $8+5+1=14$, $X$ has 13, and $W_i,B$
each have nine. At either junction take $vC_1$ at $v$,
send the other two spokes away from $v$, and split each pair of fours.
Give the nine to $C_1$. With the private spokes of $F_2$ directed
away from $F_2$ the loads at $C_1,C_2,F_1,F_2$ are at most 13 and the load at $v$ is at most 14. The private descendants of $F_2$ may attain 14, as allowed by the four-spoke orientation above. This proves $\OPT=14$.

\subsection{Fitting the additional network edge}
Use 128 rounds at the outer vertices. By Lemma~\ref{new:recur}
the pin has count 86 at its designated vertex. The four spoke counts
at a source are $(64,64,44,44)$. At each middle vertex take its output,
input and four spokes together 42 times, giving load $4+1+4=9$.
In the remaining 86 rounds take its pin and one other job. The counts
of that job in the order input and four spokes are $(38,22,22,2,2)$.
Thus each input is needed 48 times at $v$ and each output 86 times
at $X$.

Call the two $AB$ jobs $M,N$, write $P$ for the pin at $B$, and let
$s_1,\ldots,s_4$ be its spokes, in the order used above.
Use the following configurations.
\[
\begin{array}{clrl}\toprule
\text{Vertex}&\text{Configuration}&\text{Rounds}&\text{Load}\\\midrule
B&P,s_1,s_2,s_3,s_4&44&9\\
 &P,M\text{ or }P,N&21\text{ each}&9\\
 &M,N,s_1\text{ or }M,N,s_2&20\text{ each}&9\\
 &M,N&2&8\\\midrule
A&YA&63&9\\
 &M,N,f&65&9\\\midrule
Y&YA&65&9\\
 &XY&63&5\\\midrule
X&S_1,S_2,e&63&9\\
 &XY,S_1\text{ or }XY,S_2&23\text{ each}&9\\
 &XY,e&19&6\\\bottomrule
\end{array}
\]
Each $AB$ job occurs 63 times at $B$. Each output occurs 86 times
at $X$, as required. Thus $v$ must take $(e,f,U_1,U_2)$ with counts
$(46,63,48,48)$.

\txt{The network counts.}
On edge $j=0,\ldots,44$ of each path, in order from the first common
endpoint, assign counts $42+j,86-j$ at its earlier and later endpoint.
Both junctions thus receive 42 on each incident edge. Each internal
vertex $v$ receives $86-(j-1)$ and $42+j$ for some $1\le j\le44$,
so its total is 129 and both counts are at least 43.
In 42 rounds
take both jobs and at most one unit job, using $e,f,U_1,U_2$ respectively
$5,22,7,7$ times and no unit job once. Each remaining network occurrence
is used singly with the pin, in $129-84=45$ rounds. In the last 41
rounds use the pin with all four unit jobs. This gives exactly the
required counts and every row has load at most nine.

\txt{Why the junctions suffice.}
Each of the three network jobs at a junction requires 42 rounds.
Write $s_1,s_2,s_3$ for the unit spokes from $v$ to $C_1,C_2,F_1$,
respectively. At $C_1$ use the nine in 65 rounds and both fours
with $s_1$ in the other 63. At $C_2$ exchange 65 and 63 and
use $s_2$. At $F_1$ take both fours and $s_3$ in 42 rounds,
the pin with either four in 23 rounds each, and the pin with $s_3$
in 40 rounds. At $F_2$ use exactly the rows for $B$ above, with
its own four spokes. Each four now has complementary marginals.
Consequently $v$ needs counts $(65,63,46)$ on $(s_1,s_2,s_3)$.

Take the first two network jobs together in 42 rounds, with one
spoke in each, distributed as $(21,19,2)$. Take the third network
job with the pin in 42 rounds and the pin with all three spokes
in the remaining 44. This accounts for every incidence at the two
junctions. The presence
of a nine proves $T_{\rm conf}=9$.

\subsection{Graph parameters and certificate}
Let $P_j$ count the private vertices of a pin of level $j$, and $Q_j$
those added by four spokes. Then
$P_0=4$, $Q_j=4+2P_j$ and $P_{j+1}=4+Q_j+2Q_0$.
In particular $P_3=256$, $Q_3=516$.
For edge counts use $P'_0=9$, $Q'_j=9+2P'_j$ and
$P'_{j+1}=5+Q'_j+2Q'_0$. Thus $P'_3=548$ and $Q'_3=1105$.
An internal path vertex with all its private attachments accounts for
$5+2+4P_3+3Q_3=2579$ vertices and $10+4P'_3+3Q'_3=5517$
private jobs. A junction contributes $5+3P_3+Q_3=1289$ vertices
and $8+3P'_3+Q'_3=2757$ private jobs. There are 132 internal
vertices, two junctions and 135 additional network jobs. This gives
the stated numbers. An internal vertex has degree $2+1+4=7$.
The vertex $F_2$ at a junction has degree $2+1+4=7$ as well.
Direct inspection gives the same upper bound everywhere else,
counting parallel jobs. The triangle in each new pin is eliminated after its three spoke
constructions, then $p,d$ are removed. For clarity, work in the underlying simple graph and join the two remaining neighbors whenever a degree-two vertex is removed. In a spoke group remove the private attachments first, then the $F_i$ and then the $C_i$. In a transfer remove the private attachments, $B$, the two middle vertices, then $X,Y,A$. The middle vertices create only the adjacency $vX$, already present. The network reduces along its three paths to the two junctions. No elimination has more than two remaining neighbors. Conversely each triangle requires width at least two. To see planarity, reverse the elimination in the filled graph. Each new vertex can be drawn beside an existing edge or a single neighbor. Delete the fill edges and draw parallel copies alongside their original edges.

The full certificate may be generated with
\texttt{Graph-14-Check-0201.py}. It expresses all probabilities
with common denominator $128\cdot13\cdot49=81\,536$ and checks every
job, configuration, integral load and elimination step.

\subsection{Checking the integral lower bounds from the edge lists}
The integral bounds for both new examples can be independently
checked without using the forcing implications or the LP rows.
Here is the algorithm in \texttt{Graph-Orientation-0201.py}.
It uses only the edge lists. For a proposed height $H$, maintain
a fixed load $f_v$ at each remaining vertex and, for each adjacent
pair $u,v$, a set of possible load pairs $(a,b)$ at $u,v$.
An original job of size $w$ has choices $(w,0),(0,w)$. Combine
parallel sets by adding pairs in all possible ways. Delete a pair
exceeding $H$ in either coordinate, and delete pairs dominated
coordinatewise by another pair with no larger entries.

Choose a vertex $x$ with at most two neighbors. If these are
$u,v$, combine a choice $(a,b)$ on $x,u$ with $(c,d)$ on $x,v$
whenever $f_x+a+c\le H$. Record $(b,d)$ as a possible load pair
on $u,v$. Eliminate $x$ and combine the new set with any existing
one on $u,v$. For a single neighbor $u$ add the minimum feasible
$b$ to $f_u$, with feasibility meaning $f_x+a\le H$. For an
isolated vertex check $f_x\le H$. Reject whenever a required
set of choices becomes empty.

To prove this procedure, the interiors represented by different
sets are disjoint after the eliminations. Their only interactions
are the loads contributed at the remaining vertices. Hence any
two choices in the combination can be realized together when
the displayed constraint holds. Conversely a feasible orientation
induces just such a choice, possibly one that can be replaced
by a smaller pair. A dominated pair can always be replaced without
violating any upper bound. This proves equivalence before and after
each elimination by induction. A successful empty graph certifies
feasibility.

The procedure finds the required low-degree vertices directly on
both lists. The outcomes at consecutive integral heights are
\[
\begin{array}{lrrr}\toprule
 &\text{jobs}&\text{infeasible}&\text{feasible}\\\midrule
 \text{Nested transfer}&45\,889&16&17\\
 \text{Triangle pins}&733\,893&13&14\\\bottomrule
\end{array}
\]
The checks apply to the explicit instances only. The analytic
proofs establish the two bounds without reliance on the programs.

\clearpage\section{A sharp bound allowing triangle pins}\label{new:cap14}
We can also determine the exact worst gap for a larger recursive
family containing the construction of Section~\ref{new:fourteen}.
Use the scaled parameters and network of Section~\ref{new:barrier}.
Allow the original pin with an arbitrary admissible bundle or the
following new pin at any position. A new pin keeps $vd,dp$, with
$dp$ of weight $T$, and adds $pz_1,pz_2$ of weight $b$ and
$z_1z_2$ of weight $T$. Attach four spokes at each of $p,z_1,z_2$.
The pins in those spoke constructions may be chosen recursively.

In addition to the earlier options allow a construction with three
spokes at a source $v$. Start with four spokes and remove the spoke
$vF_2$. Put any construction at $F_2$, retaining its pin. All
constructions and pins end at finite depth, using fresh vertices as
before. A three-spoke construction still forces at least one of its
own three spokes to its source below $R$. Indeed, if all three leave,
$F_2$ receives a unit from its private construction and the old
four-spoke proof applies.

\begin{thm}\label{new:sharp14}
The worst ratio $\OPT/T_{\rm conf}$ in this extended family is
exactly $14/9$.
\end{thm}
\begin{proof}
Theorem~\ref{new:best} gives equality. We prove the upper bound.
Equation~\eqref{new:int} is unchanged. For clarity, if a new pin
job goes to $d$, the $T$ job goes to $p$, both $b$ jobs must go
to the $z_i$, and their $T$ job then has no eligible head below
$R$. At height $T+b$ with the pin kept at $v$, send $dp$ to $d$,
both $b$ jobs to $p$ and the $T$ job to $z_1$. Each of $p,z_1,z_2$
can take one unit. At height $R$ we may instead release the network
pin, sending $dp$ to $p$ and both $b$ jobs to the $z_i$.
Again each vertex may take one unit, since $T+b+1=R$.
For three spokes the old orientation takes $vC_1$ at $v$ and
replaces the removed unit at $F_2$ by one unit from its own
construction. These rules prove the integral upper bound by
induction. The lower bound $T+b$ still follows from a terminal
four-spoke construction. All other lower bounds are unchanged.

As before $L\ge\max(T,Db)$. Assume for a contradiction that $D\ge2$,
$b<4$ and
\[
              L=T+\eta<9R/14,\qquad 0\le\eta<(4-b)/14 .
\]
In particular $b+\eta<4$, $h+\eta<5$ and $3\eta<1$.
Use three rounds with real counts and complementary marginals.
We prove the following statements together, starting with the
innermost private constructions.
\begin{enumerate}
\item Every pin has count at least two at its designated vertex.
\item At most four selected spokes of a construction require total
count at least four at the source. Thus the total spoke count
$C$ is at least four. Four spokes require at least five.
\item A connection with $m$ inputs, output count $q$ at its middle
vertex and total input count $c$ at the external source satisfies
$c\ge mq$.
\end{enumerate}

\txt{Pins and four spokes.}
For a bundle pin use the actual weights of the pivotal jobs from
Lemma~\ref{new:pin9}, of total $M$. A losing subset has weight at
most $(M-1)/2<M/2$, since its complement within the pivotal jobs beats it by at least one. Indeed, the full complement wins and deleting all nonpivotal jobs preserves that decision. The two pivotal parts thus have weights at most $b$ and at least $b+1$, respectively.
The three-round counting inequality is
$3M\le(3-\gamma)M+(3-\gamma)M/2$, so $\gamma\le1$.
For four spokes, in the calculation with the two $C_i$, the
rounds without a pin allow at most two occurrences of the $b$ jobs
at each $F_i$. This gives $C\ge3\cdot3-4=5$.

For a new pin let $\gamma$ count $dp$ at $p$.
The two $z_i$ cannot take their $b$ job with their shared $T$ job.
Hence $p$ must take at least three occurrences of the $b$ jobs
together. Among the $3-\gamma$ rounds without $dp$, at least
$\gamma$ rounds therefore take both. In those rounds at most
one unit fits. In the other rounds without $dp$ at most four
spokes are available, and with $dp$ no unit fits. Consequently
\[
                       5\le4(3-\gamma)-3\gamma,
\]
giving $\gamma\le1$. This suffices at $d$ and hence at $v$.
This step uses only the four spokes at $p$ and the shared $T$ job
of the two other vertices.

\txt{A small value of $b$.}
For $b\le1+\eta$ the pivotal total in a bundle pin is at most
$T=2b+1<4$. Keeping $(M-1)/2$ in the preceding count bounds
$\gamma\le3(M-1)/(3M-1)<1$. For a new pin, a single $b$ job
at $p$ leaves at most two unit places, since
$h+\eta\le2+2\eta<3$. Moreover $L<4$. Thus even a round without
$dp$ has at most three unit places, and a double has at most one.
The four-spoke demand of five implies
$5\le3(3-\gamma)-2\gamma$, or $\gamma\le4/5$.
All pins then have count strictly above two. Starting at a network vertex, follow the construction at $B$ of
a transfer or at $F_2$ of a three-spoke construction. Finite depth
gives a four-spoke construction at a source with an $h$ pin. Indeed the search follows the child at $B$ or $F_2$ only, so each new source on that branch has an $h$ pin. At the final source the total capacity for spokes is strictly
less than $2\cdot1+1\cdot3=5$, a contradiction. Here the pin and
four-spoke estimates can first be proved independently by induction
on pin depth. They use no statement about transfers or connections.

\txt{A pinned source.}
We may assume $b>1+\eta$. Thus three $b$ jobs do not fit.
Suppose a construction at a vertex with an $h$ pin has a set of
at most four spokes of total count at least four. We show that
the total count $n$ of additional $b$ jobs there is at most three.
In any round let $j$ count the $b$ jobs and $I$ indicate absence
of the pin. The number of selected spokes taken is at most
$3(1-j)+4I$. With the pin there are at most three unit places
when $j=0$ and none when $j=1$, and $j=2$ is impossible.
Without the pin at most four selected spokes are available,
and if $j=2$ at most one fits. This verifies the inequality.
Summing gives $4\le3(3-n)+4$, as claimed.
We prove the stronger assertion about a selected set of at
most four spokes as part of the induction.

\txt{Connections.}
With the induction hypothesis $C\ge4$, if $b\le m+\eta$
then $L<2m+2$ and $h+\eta<m+2$. As in Section~\ref{new:barrier},
$c\ge C-(m+1)+mq\ge mq$, because $m\le3$.
Otherwise $q\le1$ and for any $d$ spokes of total count $Z$
at $W$ the estimate from~\eqref{new:pick} becomes
\[
                 c\ge Z-q(4-m)-(1-q)d.
\]
For three or four spokes take all of them. Since $C\ge4$ this gives
$c\ge mq$. The case of a transfer at $W$ is proved below.

\txt{Three spokes.}
Let $p$ count the $T$ job at $C_2$. The pinned source $F_2$
must take at least $2p$ occurrences of $b$, so $p\le3/2$.
The two $C$ spokes together cost at least three, and the remaining
$F_1$ spoke costs at least $2(3-p)-2\ge1$. Thus $C\ge4$.

\txt{Transfers.}
Let $p$ count $YA$ at $A$. At the pinned source $B$ the two $b$
jobs have count at least $2p$, so again $p\le3/2$.
Let $q_i,c_i,m_i$ be the connection parameters.
For clarity, $X$ receives $XY$ at least $3-p$ times. It can then receive at most one of $e$ and the two outputs, since $b\ge1$ and $h+b+1>L$. Thus the three jobs occur there at most $3+2p$ times. The outputs already account for $6-q_1-q_2$ of these occurrences. The source must therefore receive $e$ at least $6-2p-q_1-q_2$ times and $f$ at least $p$ times. As in~\eqref{new:direct}, the two direct spokes require at least
$6-p-q_1-q_2\ge 9/2-q_1-q_2$.
The input groups together contribute at least
$m_1q_1+m_2q_2$. Choosing the largest count in each input group
already contributes at least $q_1+q_2$. The two direct spokes and
these two inputs therefore have total count at least $9/2$.
This proves the selected-spoke assertion, even with four spokes
throughout.

If the transfer is at $W$ in the remaining connection case,
select just these four spokes there. The estimate gives
$c\ge9/2-q(4-m)-4(1-q)=1/2+mq$.
This closes the induction. Every network vertex has count at
most three on the network jobs. Hall's condition contradicts
$D\ge2$ as before.
\end{proof}

\clearpage\section{Recognizing a gap on planar graphs}\label{new:recognition}
We next ask whether a given graph has a large configuration LP gap.
We can keep the fractional optimum fixed and make the integral
optimum depend on satisfiability.

\begin{thm}\label{new:hard}
On planar loopless multigraphs of maximum degree seven and maximum
multiplicity three with weights in $\{1,4,5,8,9\}$, the displayed
decision problem is coNP-complete for every fixed rational
$13/9\le\lambda<14/9$.
\[
                  \text{Is }\OPT/T_{\rm conf}>\lambda\text{?}
\]
For the comparison $\OPT/T_{\rm conf}\ge\lambda$ the range is
$13/9<\lambda\le14/9$. The reduction gives $T_{\rm conf}=9$
in both cases. The two integral optima are exactly 13 and 14.
\end{thm}

\note{The comparison for approximation hardness would be $14/13$.
The number $14/9$ in Theorem~\ref{new:hard} compares an integral
optimum with the full configuration LP on the same instance.}

\subsection{Five weights and a forced job of weight four}
First modify the level-zero pin in Section~\ref{new:fourteen}.
Use the three parallel jobs $4,4,1$. Their sum is nine, so the
same proof forces the pin below 14. They also allow
$\alpha_0=1/4$. In four rounds use the same rules as in
Lemma~\ref{new:recur}, taking $dp$ once at $p$ and taking $p\ell$
with a different single bundle job in each remaining round.
At $z$ take the bundle three times and $\ell z$ once.
This covers every job.

For $1\le j\le4$ use $\alpha_j=(1+4\alpha_{j-1})/7$ and then
take $\alpha_5=21/64$. Indeed the unrestricted recurrence has
value $1/3-(4/7)^j/12$ at level $j$, which exceeds $21/64$
at $j=5$ since $(4/7)^5<1/16$. At level four it is still below
$21/64$. The proof of Lemma~\ref{new:recur} applies since
$1/4\le\alpha_j\le\alpha_{j+1}$ and $7\alpha_{j+1}\le1+4\alpha_j$.
In particular the four-spoke demands at each level-zero side
vertex $z_i$ of a new pin are all $1/2$ and fit in its non-nine
rounds. Use level five in place of level three throughout the
outer construction. This also proves a five-weight version of
Theorem~\ref{new:best} with maximum multiplicity three and with
more vertices.

\txt{A useful boundary condition.}
A network vertex equipped with the modified private attachments
still accepts at most one network job below 14. At height 13 it
can accept any one. To verify the latter assertion, use the
orientation for $D\le1$ in the proof of Theorem~\ref{new:sharp14}.
At a junction use the three-spoke orientation of
Section~\ref{new:fourteen} with one private unit taken at $F_2$
and all four-spoke groups oriented with exactly one unit at their
sources. At an internal vertex $v$ the load is $5+4+1=10$, at $X$ it is 13, and four spokes
are oriented with one spoke taken by their source. All the inner
pins keep their designated heads. At height 14 the vertex can
accept any two network jobs by Section~\ref{new:fourteen}.
At LP height nine a junction accepts the vector $(42,42,42)$
in 128 rounds. An internal vertex accepts any vector of network counts summing
to 129 out of 128, provided two of these counts are at least 42
and each is at most 128. Indeed the only use of this vector in
that proof is to reserve 42 joint occurrences of the chosen two
jobs and to supply the remaining 45 occurrences singly.

\begin{lem}\label{new:port}
At a specified vertex $z$ we can attach a single job of weight four
with the following properties.
\begin{enumerate}
\item Below height 14 it is forced into $z$, with a private completion
at height 13. The private construction alone needs height at least 13.
\item At height 14 it can be sent away from $z$.
\item At height nine in the LP it requires only $42/128$ at $z$.
\end{enumerate}
\end{lem}
\begin{proof}
Create a path $v_0,\ldots,v_{44}$ and a cycle of length 45 meeting
the path only at $v_{44}$. Add $zv_0$. All these edges have weight
four. Equip each of the $45+44=89$ private vertices with the modified
attachments just described, using the junction at $v_{44}$.
The 89 internal network jobs use all
89 available heads below height 14. Thus $zv_0$ must go to $z$.
Orient the cycle consistently and the path away from the cycle.
This realizes the private completion at height 13. A terminal
four-spoke group forces at least 13 independently, because the
vertex $C_i$ taking the nine cannot take a four below 13, which
would give $F_i$ load at least $5+4+4=13$.
At height 14 send the extra job to $v_0$ in the same orientation.

For the LP, $v_0$ takes $zv_0$ in 86 rounds and its first path job
in 43 rounds. At $v_i$ the preceding job has count $86-i$ and
the next one $43+i$ for $0\le i<44$, treating $zv_0$ as the
preceding job at $v_0$. At $v_{44}$ the preceding count is 42.
Give its two cycle jobs count 42 each. In cyclic order the 44
remaining vertices have incoming counts $86,85,\ldots,43$ on
the preceding edge and counts summing with them to 129 on the next.
In particular the last has count 86 on its edge to $v_{44}$.
Adjacent counts thus sum to 128 on every job. Every private vertex
other than the junction has total count 129 and two counts at least 42.
The junction receives three counts of 42. The boundary
condition proves the LP assertion.
\end{proof}

\subsection{The reduction}
Start from a nonempty planar 3-SAT instance with exactly three
distinct variables per clause. This restriction is NP-complete,
for example by Pilz~\cite[Theorem~5]{pilz}, forgetting the
additional linking cycle. Use a planar embedding of the incidence
graph and omit unused variables. For a variable with $r$ occurrences
replace its occurrences in cyclic order by distinct copies
$x_1,\ldots,x_r$. Add the $r$ implication clauses
$\neg x_i\lor x_{i+1}$, with indices modulo $r$. For $r=1$ the
additional clause is a tautology. The implications force all copies
to agree, since a true copy forces every successor to be true.
Thus the formula has the same satisfiability status. Each copy occurs
once in an original clause and once with each sign in the implication
clauses.

Create a positive and a negative sign vertex for each copy and join
them by a job of weight eight. For each clause create a vertex and
join it to the appropriate sign vertex of each of its occurrences
by a job of weight four. Put one attachment of Lemma~\ref{new:port}
at each sign and each original clause vertex, and two at each
implication clause vertex.

\txt{The integral cases.}
At height 13 each attachment forces a four into its outside vertex.
The vertex receiving the eight therefore cannot receive an occurrence
job. Declare the other sign true. Each original clause can take at
most two occurrences, and each implication clause can take at most
one, since four fours weigh 16. Thus every clause sends at least one
job to a true sign. Conversely, from a satisfying assignment send
the eight to the false sign, and one true occurrence per clause to
its sign. Send all other occurrences to their clauses. Each true
sign has at most two occurrence jobs, so the loads outside the
attachments are at most 12. The private completions need exactly 13.

At height 14 send every attachment job away from its outside vertex.
Keep every occurrence at its clause and orient the eights arbitrarily.
The maximum load outside the attachments is at most 12. The integral
weights now show that an unsatisfiable formula gives optimum exactly 14.

\txt{The common LP solution.}
Use the attachment probabilities from Lemma~\ref{new:port}.
Give every original occurrence marginal $1/2$ at its sign and every
implication occurrence marginal $1/3$ at its sign. The clause receives
the complement. Give the eight marginal $2/5$ at the sign of the
original occurrence and $3/5$ at the other sign.
All jobs other than the eight at a sign have weight four. If the
available probability mass for fours is $p$, it suffices that each
of their marginals is at most $p$ and their sum is at most $2p$.
Indeed, divide by $p$ when $p>0$. The polytope
$0\le x_i\le1$, $\sum x_i\le2$ has integral vertices. Two fractional
coordinates allow opposite perturbations, and a single fractional
coordinate can be perturbed because the sum cannot be tight.
A convex combination of vertices therefore yields subsets of size
at most two. The case $p=0$ is immediate. The same test applies
at the clauses with $p=1$.

Writing $a=42/128$, the four checks are
\[
\begin{array}{lcc}\toprule
\text{Vertex}&p&\text{Sum of the four-job marginals}\\\midrule
\text{Sign of original occurrence}&3/5&a+1/2+1/3\le6/5\\
\text{Other sign}&2/5&a+1/3\le4/5\\
\text{Original clause}&1&a+3/2\le2\\
\text{Implication clause}&1&2a+4/3\le2\\\bottomrule
\end{array}
\]
Each individual marginal is at most the indicated $p$. Take the
eight alone on the remaining mass at each sign. Every job has
coverage exactly one and all these sets fit at nine. A private
job of weight nine proves equality of the LP optimum.

\txt{Planarity and complexity.}
Draw the sign vertices inside a disk around the original variable,
using the cyclic order
$x_1^+,x_1^-,c_1,x_2^+,x_2^-,c_2,\ldots,x_r^+,x_r^-,c_r$,
where $c_i$ is the implication clause to the successor. Each
original edge can follow its old curve to the appropriate sign.
Every private attachment is planar and joins the rest through a
single edge. Each outside vertex has degree at most four, and
the private degree bound of seven is unchanged. The only triple
parallel jobs are the new base bundles. The construction has
constant size per occurrence, although that constant is large.

For membership in coNP on the stated graph class, enumerate the
at most $2^7$ configurations per vertex and test the LP at the
possible subset sums. This computes $T_{\rm conf}$ in polynomial
time. An integral orientation witnesses the complementary
comparison. Unsatisfiability gives precisely the high side in
each of the two claimed ranges, completing the proof of
Theorem~\ref{new:hard}.

\subsection{A version with at most two parallel jobs}
\begin{cor}\label{new:double}
There is a connected planar multigraph of treewidth two, maximum
degree seven and maximum edge multiplicity two, with full LP optimum
nine and integral optimum fourteen. The recognition result of
Theorem~\ref{new:hard} holds with maximum multiplicity two if the
weights two and three are also allowed.
\end{cor}
\begin{proof}
It suffices to replace the level-zero pin used in this section.
Keep $vd$ and $dp$ as before. From $p$ use the path
$p,\ell_1,u,\ell_2,z$ with successive weights $5,9,5,9$.
Between $p$ and $u$ put jobs $a,b$ of sizes one and two.
Between $p$ and $z$ put jobs $c,f$ of sizes two and three.
Put a single job $r$ of size four between $u$ and $z$.

If the pin is released below height fourteen then the path forces
nines at $p,u,z$. Each has room for only four further units.
If $r$ goes to $u$, both $a,b$ must go to $p$, leaving only one unit
there. This sends both $c,f$ to $z$, exceeding four.
If $r$ goes to $z$, both $c,f$ must go to $p$, again exceeding four.
Conversely when the pin is kept at its designated vertex, send $dp$
to $d$, the path nines to the $\ell_i$, and the fives to $p,u$.
Give $a,b$ to $p$, $c,f$ to $z$ and $r$ to $u$. This completion
already fits at height nine.

Use four LP rounds. At $d$ take the pin once and $dp$ three times.
At each $\ell_i$ take its five once and its nine three times.
At $p,u,z$ take the adjacent incoming nine of the forced path
(including $dp$ at $p$) once. In the other three rounds both $p$
and $u$ always take their outgoing five. The additional jobs are
\[
\begin{array}{c|ccc}
 &1&2&3\\\hline
 p& a,f & b,c & a,b\\
 u& r & a,b & a,b\\
 z& c,f,r & c,f,r & c,f,r
\end{array}
\]
In this table the rows of different vertices are separate
distributions. The counts for $a,b,c,f,r$ are respectively
$2+2,2+2,1+3,1+3,1+3$. All loads are at most nine. Thus the
initial absence probability is still $1/4$. The calculations for
all higher levels and all external vertices are unchanged.

The new private degree is at most six. Eliminate $\ell_1,\ell_2$
and then $z,u,p,d$, leaving the designated vertex. There are at most
two later neighbors at every step, even with the fill edges. Thus
the replacement preserves planarity, the width bound for the gap
example, and the degree bound in both constructions.
\end{proof}
\clearpage\section{An exact upper bound at integral height nine}\label{nine:section}
For integer weights, the number nine is large enough to see a gap
above $3/2$. We show that at this threshold the value $14/9$ cannot
be improved by any choice of graph or of the integer weights.
The proof also gives a polynomial rounding algorithm. We treat weight three separately. Three such jobs
fit in one configuration. Even two cannot fit with a job of
weight at least four.

\begin{thm}\label{nine:th}
Suppose every job has a positive integer weight and at most two
eligible machines. If the full configuration LP is feasible at
height nine, one can construct in polynomial time an assignment
of height at most fourteen.
\end{thm}

\subsection{The three length rules}
A configuration at a vertex is a subset of its incident jobs of
weight at most nine. Use any local distributions on configurations
whose inclusion probabilities cover every job to extent at least
one. Delete surplus occurrences, splitting probability mass if
needed, so the marginals of each job add to one. The LP can itself
be solved in polynomial time, since each configuration has at most
nine jobs. Zero weights, if present, may just be omitted and
restored at the end.

For a marginal $x$ and a positive integer weight $w$ define the length by
\[
 \begin{aligned}
 y_w(x)&=\begin{cases}
 x,& w=1,2,\\
 \phi(x),& w=3,\\
 \min\{1,\max\{0,3x-1\}\},&4\le w\le9,
 \end{cases}
 \\[2pt]
 \phi(x)&=\begin{cases}
 \max\{0,3x/2-1/6\},&0\le x\le1/3,\\
 x,&1/3\le x\le2/3,\\
 1-\phi(1-x),&2/3\le x\le1 .
 \end{cases}
 \end{aligned}
\]
The formulas at the breakpoints agree. All three rules are
nondecreasing and give complementary lengths. A fixed job gets
length one. At each vertex lay the positive lengths consecutively
from zero in nonincreasing weight order. Cut at the positive
integers to obtain slots. Match each job to a slot it overlaps
in positive length. The overlaps sum to one per job and at most
one per slot. Thus any set of jobs has at least as many neighboring
slots, and a covering matching exists by Hall's theorem and can
be found by augmenting paths. Send each job to the owner of its slot.

The peak of a slot is the largest weight meeting it in positive
length. We bound the sum $P$ of the peaks at one vertex. For each
integer $i\ge1$, the number of peaks at least $i$ is exactly the
ceiling of the sum of the lengths of jobs of weight at least $i$.
The reason is that those jobs occupy a prefix. Summing these counts
gives $P$.

\subsection{Local estimates}
Omit zero lengths throughout. Call jobs of weight at least four
large. For this local analysis only, reduce any large marginal above
$2/3$ to $2/3$ by deleting occurrences. This preserves all lengths and
only frees space. If there are $n$ remaining large jobs, let $x_i,y_i$
denote their marginals and lengths, $w_i$ their weights, and put
\[
 Z=\sum_{i=1}^n x_i,\qquad Y=\sum_{i=1}^n y_i,\qquad j=\lceil Y\rceil .
\]
Then $1/3<x_i\le2/3$, $y_i=3x_i-1$ and $Z=(n+Y)/3$.
At most two large jobs fit, so $Z\le2$ and
$Y\le\min(n,6-n)\le3$. Hence $j$ counts at most three large peaks.
At most one peak is at least five. Indeed jobs of weight at least
five have total marginal at most one. At most two of them have
positive length and their lengths sum to at most one.
Write $s$ for the largest weight if $n>0$.

For weights one, two and three let $A,B,C$ be the respective
sums of marginals and $C'$ the sum of lengths for weight three.
Write $k$ for the number of weight-three jobs with marginal
strictly above $2/3$ and put $E=\sum_{w=3}(\phi(x)-x)_+$,
where $r_+=\max(r,0)$. We will use the two bounds
\begin{equation}\label{nine:phi}
 E\le k/9,\qquad
 3x-2\phi(x)\ge1/3\quad
       \text{if }x\le2/3\text{ and }\phi(x)>0 .
\end{equation}
The first follows since the excess on the upper part of the rule
peaks at $x=8/9$, with value $1/9$. The second is an equality on
the positive lower part through $1/3$ and follows from $\phi(x)=x$
on the middle part. In particular $C'\le C$ if $k=0$.

Let $L_1=Y+C'+B+A$, $L_2=Y+C'+B$ and $L_3=Y+C'$.
Let $D$ be the sum of the large peaks minus $3j$, with $D=0$
when $j=0$. Thus $D=s-3+(j-1)$ if $j\ge1$.
Our exact expression and a useful strict estimate are
\begin{align}
 P&=D+\lceil L_1\rceil+\lceil L_2\rceil+\lceil L_3\rceil ,
                                                    \label{nine:peak}\\
 P&<12+D+3Y-\sum_i w_i x_i+3E .                     \label{nine:coarse}
\end{align}
Indeed $\lceil L\rceil<L+1$ and
$A+2B+3C+\sum_iw_ix_i\le9$. It suffices to prove $P<15$,
as $P$ is integral. With no large job, $k\le4$ since $C\le3$,
so~\eqref{nine:coarse} already suffices.

\subsection{One large peak}
Let $j=1$. If $s\ge7$, all threes are incompatible with this
first job, so $k=0$. Otherwise $k\le3$. In fact each configuration
containing the first job has at most one three instead of three,
so $C\le3-2x_1<7/3$, using index 1 for the first job.
For $n=1$ the term $s-3+3Y-s(1+Y)/3$ is at most $s/3$ by setting
$Y=1$. Thus~\eqref{nine:coarse} gives $P<12+(s+k)/3\le15$.

For $n\ge2$ use
\begin{equation}\label{nine:basic}
 3Y-\sum_iw_ix_i
 \le (5Y-4n-s+4)/3 .
\end{equation}
This follows by subtracting $4Z+(s-4)/3$.
For $Y\le1$ it gives
$P<12+(2s-4n+k)/3$. This suffices for $s\le8$ or $n\ge3$.
If $s=9,n=2$ and the other large job weighs at least five,
subtract a further $1/3$ in~\eqref{nine:basic}, which suffices too.

\txt{The exceptional pair of weights nine and four.}
Let $p$ be the marginal of the nine and $q=1-p<2/3$. The four has
marginal $q-v$ for some $v\ge0$. We have
\[
  Y=1-3v,\qquad A+2B+3C\le5q+4v,\qquad
  C\le q+2v,\qquad B+C\le2q+2v.
\]
Indeed in the $q-v$ mass with a four there is room for at most one
three and at most two jobs of weights two or three. In the $v$ mass
with neither large job the corresponding bounds are three and four.
As $C'\le C$, it follows that $L_3<2$, $L_2<3$ and
\begin{equation}\label{nine:one}
 L_1\le 1+5q+v-(B+C')-(3C-2C').
\end{equation}
We need the sum of the three ceilings to be at most eight.
If $L_3>1$, then $C'>3v$ and~\eqref{nine:phi} gives
$3C-2C'\ge1/3$. Thus $L_1<4$, and even $L_1<3$ when
$L_2>2$ because then $B+C'>1+3v$. The ceiling sums are at most
$4+2+2$ and $3+3+2$, respectively.
If $L_3\le1$, we have $L_1<5$ by~\eqref{nine:one} and
$v\le q<2/3$. When $L_2>2$ the same equation gives $L_1<4$.
Here the ceiling sums are at most $5+2+1$ and $4+3+1$.
This explains the use of the lower part of $\phi$.

\subsection{Two large peaks}
First suppose $n=2$. The two weights $s,w$ sum to at most nine,
since an incompatible pair has marginal sum at most one, thus
length sum at most one. In particular $s,w\le5$. We have
\[
 D+3Y-\sum_iw_i x_i
   =\frac{s+w}3-\sum_{i=1}^2(9-w_i)(1-y_i)/3
   \le3-\frac43(2-Y).
\]
No three fits with both jobs. The probability of a pair is at
least $Z-1$, so each three has marginal at most $2-Z$.
Also $C\le3-Z<2$ by counting jobs in each configuration.
Thus $k\le2$. At any marginal above $2/3$,
$\phi(x)-x\le(x-2/3)/2\le(2-Y)/6$ since $Z=(2+Y)/3$.
Consequently $3E\le2-Y$ and~\eqref{nine:coarse} suffices.

Now let $n\ge3$. Then $Z>4/3$, so the same pair argument gives
$k=0$. For $s\le6$ use~\eqref{nine:basic} with $Y\le2$ and
$D=s-2$. It gives $P<12+(2s-4)/3\le15$.

For $s\ge7$ put $p=x_1$, $q=1-p<2/3$ and $h=9-s$.
Every other large job must occur outside the first. Their total
marginal $Z'$ is at most $2q$. Thus
$Y=2-3q+3Z'-(n-1)\le3+3q-n$. Since $Y>1$, this forces $n=3$
and $Z'>q+1/3$. Counting the capacity and the available numbers
of twos and threes gives
\[
 A+2B+3C\le hp+9q-4Z',\quad
 B+C\le\lfloor h/2\rfloor p+2(2q-Z'),\quad
 C\le2(2q-Z').
\]
Outside the first job, a configuration with zero, one or two of the
other large jobs admits at most four, two or zero jobs of weights
two and three. The first job never fits with a three. Hence
\[
 L_1\le hp+6q-Z'<3+h/3,\quad
 L_2\le\lfloor h/2\rfloor p+q+Z'\le\lfloor h/2\rfloor p+3q,
 \quad L_3\le3q<2 .
\]
In the first inequality use
$hp+5q-1/3=h+(5-h)q-1/3<3+h/3$.
For $h=0,1,2$ the respective upper bounds for the three ceilings
are $(3,2,2),(4,2,2),(4,3,2)$. Their sums plus $D=s-2$
are all fourteen.

\subsection{Three large peaks}
Here $n=3$ since $n+Y\le6$ and $Y>2$. Also $s\le5$,
since a job of weight at least six is incompatible with both
other large jobs, giving $Y\le3q<2$ as above. A pair of large
jobs excludes a three, so $k=0$ since $Z>5/3$. Counting as above,
$B+C\le2(2-Z)$ and therefore
\[
 L_3\le L_2\le Y+4-2Z=2+Y/3\le3 .
\]
Thus no further peak exceeds one. Finally
\[
 L_1\le Y+9-4Z-(s-4)x_1=6-Z-(s-4)x_1 .
\]
This is below five for $s=4$ and below four for $s=5$.
The first three peaks total $s+8$. At most two further unit
peaks occur when $s=4$ and at most one when $s=5$. This proves
Theorem~\ref{nine:th}. \hfill$\square$

\subsection{An independent finite check}
The proof above uses no enumeration. A second check is included
in \texttt{Graph-Nine-0201.py} and \texttt{Graph-Nine-0201.json}.
We explain its interpretation so the integer tests can be replicated.

There are at most five positive large jobs. List their weights,
the number $k$ of high-marginal threes, the number $j$ of large
peaks and, for $k=0$, whether any three has positive length.
If $P\ge15$, there are integers $a_1\ge a_2\ge a_3\ge j$
summing to $15-D$ with $\lceil L_i\rceil\ge a_i$.
Indeed $D+3j\le13$, and one can decrease the three ceilings
one unit at a time, keeping them ordered and at least $j$.
A positive $a_i$ requires $L_i>a_i-1$.

List all rows given by a subset of the large jobs and the counts
of the other sizes fitting at nine. The count of high threes in a
row cannot exceed $k$. Unused capacity may be filled with extra
ones as this only increases $L_1$. Let $H$ now denote the expected
number of high threes. For $k>0$ the three simultaneous upper
bounds on $C'$ used by the checker are
\[
           C+k/9,\qquad C+H/2-k/3,\qquad C-H+k .
\]
They follow from the three bounds $1/9,x/2-1/3,1-x$ on the
excess at each high marginal. Otherwise use $C'\le C$ and,
if a positive three exists, $2C'\le3C-1/3$.
For each ceiling requirement use all these upper bounds, always
weakening the requirement. Together with the marginal and
large-length constraints this gives necessary linear inequalities
on expectations. Clearing denominators, write each as the
expectation of a function on rows being nonnegative or positive.

For each of the 3765 cases, the certificate gives nonnegative
integer multipliers with a positive multiplier on at least one
strict inequality. Their weighted sum is nonpositive on every row,
contradicting strict positivity in expectation. The checker verifies
all 95\,716 row tests directly. The optional generator uses a linear
program to suggest multipliers. Only integer inequalities are used
to accept them.
\begin{cor}\label{nine:exact}
Among all Graph Balancing instances with positive integer weights
and $T_{\rm conf}=9$, the maximum full configuration LP gap is
exactly $14/9$. The same maximum holds on connected planar
multigraphs of treewidth two, maximum degree seven and maximum
multiplicity two.
\end{cor}
\begin{proof}
Theorem~\ref{nine:th} is the upper bound. The lower bound is
Corollary~\ref{new:double}, where every job has precisely two
distinct eligible endpoints.
\end{proof}
Nothing here bounds the gap by $14/9$ at arbitrary rational sizes.
Scaling by a common denominator usually changes the threshold nine.

\clearpage\section{Removing parallel jobs}\label{simpleextension}
\begin{cor}
There exists a simple graph with $T_{\rm conf}=9$ and $\OPT=14$.
\end{cor}
\begin{proof}
The proof uses the notation and transfer of Section~\ref{new:fourteen}.
We make no claim here about planarity or maximum degree.
All counts below are out of 128 except inside recursive pins.
A group at a source consists of four unit jobs to fresh vertices.
It must force at least one into the source below height fourteen.
At fourteen all four must be able to leave.

\paragraph{A first group.}
Take two disjoint pairs, with a nine on each pair, and all four
cross edges of weight four. Join the source to each of the four vertices
by one unit. If all units leave, the two vertices receiving nines
cannot take their common four below fourteen. At fourteen orient the
cross cycle consistently and the two nines arbitrarily. For the LP
each vertex takes its nine half the time and both fours with the
unit otherwise. The source counts are all 64.

\paragraph{Replacing a four.}
Replace an edge by a path of weights $4,9,4$ and give each new
internal vertex a group. Below fourteen whichever receives the nine
cannot receive its four. Therefore at least one external endpoint
takes a four and one can recover an orientation of the old edge
without increasing external loads. At fourteen either orientation
extends by giving the nine to the internal vertex adjacent to the
chosen endpoint, the other four to the other internal vertex and
sending both groups out. For endpoint counts $a,128-a$, give the
internal vertices counts $a,128-a$ respectively on the nine and
take the respective four in all other rounds. A group can be inserted
if each required source count fits in these other rounds. All four unit jobs fit together with a four. More precisely, for a free mass $c/128$ and demands $d_i/128$ with $d_i\le c$, number the free rounds from 1 to $c$ and take unit $i$ in rounds 1 through $d_i$. Thus only the maximum individual demand matters. In particular for $a=64$ use
the first group. Replacing just one of two parallel fours suffices.

\paragraph{Simple pins.}
Start the triangle recursion directly with the first group at $p$
and both side vertices. At the side vertices put all four units
beside the four in the half of the rounds without a nine.
The first absence probability is $2/7=(1+4/4)/7$, since the initial
group has exactly the demands of the four spokes for parameter $1/4$.
Use the recursion of Lemma~\ref{new:recur} (the pin recurrence),
always using the first group at the two side vertices. At $p$ use
the preceding pin level in the ordinary four spokes. Replace one
four of each parallel pair in these spokes by the balanced path just
proved, since both marginal counts are 64. Thus these constructions
are simple by induction. After five applications starting at $1/4$
the unrestricted value is $1/3-(4/7)^5/12>21/64$.
Stop the last step at $21/64$. This is feasible because the preceding value $1/3-(4/7)^4/12$ is less than $21/64$, so the four residual demands in Lemma~\ref{new:recur} stay nonnegative and their sum still fits. The final ordinary four spokes have
source counts $64,64,44,44$. All extensions at fourteen preserve
the orientations in Section~\ref{new:fourteen}.

\paragraph{A group with smaller demands.}
Now use one transfer as a group at a new source, without a pin or
network jobs at the source. Its four units are $e,f,U_1,U_2$.
If all leave, each middle vertex has eight plus two units and
must send its four to $X$. Hence $X$ sends the five to $Y$,
which sends the nine to $A$. With its unit $A$ sends both fours
to $B$, impossible with the pin and a forced unit.
Here we already replace one $AB$ edge by the balanced path.
At fourteen the orientation of Section~\ref{new:fourteen} also works with $e$
sent to $X$, whose load becomes fourteen.

Keep the middle-vertex distributions of Section~\ref{new:fourteen}. Thus each
input has source count 48 and each output has count 86 at $X$.
Give $A$ the nine 62 times and take $f$ in the other 66 rounds,
with one four in all 66 and the other in 64 of these. Replace
the latter by the balanced path. At $B$ take both fours 42 times,
one or the other with the pin 20 and 22 times respectively, and
the pin with all four units 44 times. In the 42 double rounds
add the first unit 20 times and the second 20 times disjointly.
At $Y$ take the nine 66 times and the five 62 times.
At $X$ take both outputs and $e$ 62 times, the five with each
individual output 24 times each and the five with $e$ 18 times.
Thus the four source counts are $48,62,48,48$.
To check the asymmetric pair, name the four taken 66 times at $A$ first. It receives $42+20=62$ occurrences at $B$, while the second receives $42+22=64$. The two output counts at $X$ are each $62+24=86$. The count of $e$ there is $62+18=80$. All rows fit at nine and the group is simple.

\paragraph{Conclusion.}
Use these last groups inside replacement paths for one four
in each remaining parallel pair in the outer transfers and
junctions. The counts at the endpoints there are 63 and 65,
so the smaller available count 63 suffices for every group job.
All replacements use disjoint private vertices and introduce no
parallel jobs. The preceding implications transfer the lower bound
of fourteen and the explicit orientation at fourteen. The local
distributions transfer LP feasibility at nine and a nine is present.
Thus the ratio is exactly $14/9$ with two distinct choices even
on a simple graph. This proof does not rely on an expanded certificate.
\end{proof}

\appendix
\clearpage\section{How far can recursive connections go?}\label{ch:Depth}
\subsection{Statement}\label{Depth-1}
A Graph Balancing instance consists of positive-weight jobs, each
with two distinct eligible vertices. Parallel jobs are allowed.
At height $T$ the full configuration LP gives each vertex a distribution
on sets of incident jobs of total weight at most $T$. For every job
the two inclusion probabilities sum to one. Any excess coverage
can be removed by deleting jobs from some sets.

Consider parameters
\[
 g<b<6g,\qquad h=b+g,\qquad T=2b+g,\qquad R=T+h,
 \qquad g>0.
\]
The range is exactly $20/13<R/T<5/3$. In this section a unit
means weight $g$. Take any loopless network on at least one vertex with jobs of weight $b$.
At each network vertex put one pin of weight $h$ and one of the
finite constructions defined in Sections~\ref{Depth-2} and \ref{Depth-3}. Depths, branching
choices and pin bundles can vary independently.

\begin{thm}\label{Depth:main}
If the full configuration LP at $T$ is feasible, every network
component is a tree. In this case
there is an explicit integral orientation of height strictly below $R$.
\end{thm}

In particular the method of forcing an excess network edge
cannot achieve a ratio above $20/13$ in this family. At $b=6g$
the construction in Section~\ref{ch:Twenty} attains $20/13$. It uses two
connections with two input jobs each and no further recursion beyond
the first four-spoke construction. The strict endpoint matters.

\note{Section~\ref{Depth-7} computes the exact integral optimum. Sections~\ref{Depth-8}--\ref{Depth-10} prove the sharp gap bound at the actual LP optimum. They also allow arbitrary pin bundles and $mg=b$. It gives no general upper bound on the configuration
LP gap or on approximation hardness. In particular it does not cover
sharing internal vertices between different connections.}

\txt{Units for the proof.}
Multiply every LP probability by 16 and call the result a count.
These are real numbers. One may imagine 16 rounds, with fractions
of rounds allowed. A job has count 16 across its two endpoints.
No simultaneous coupling of the distributions is assumed.

\subsection{Pins and the first construction}\label{Depth-2}
\txt{A pin.}
A pin of weight $s\ge h$ at $z$ has private vertices $d,p,a,B$
and jobs $dz,dp,pa,aB$ of weights $s,T,h,T$, respectively.
There are $n$ equal jobs of weight $l>0$ between $p,B$, where
\[
 nl\le T,\qquad n\ge 2\lceil h/l\rceil-1.
\]
Since $T\ge nl\ge2h-l$, we have $l\ge g$. These jobs cannot split into two loads both strictly below $h$.
At height below $R$, if $d$ receives $dz$, then $p,a,B$ must
respectively receive $dp,pa,aB$, contradicting that fact.
When $z$ receives $dz$, give $dp,pa,aB$ to $d,p,a$ respectively
and all $n$ jobs to $B$.

\begin{lem}\label{Depth:pin}
The pin has count at least 11 at $z$ in every feasible LP at $T$.
\end{lem}
\begin{proof}
Let $\gamma$ be its count at $d$ and $y$ the count of $pa$ at $p$.
Then $p$ takes $dp$ at least $\gamma$ times and $B$ takes $aB$
at least $16-y$ times. Thus $y\le16-\gamma$.
Writing $k=\lfloor b/l\rfloor$, count bundle jobs at $p$ and $B$:
\[
 16n\le n(16-\gamma-y)+ky+ny\le (n+k)(16-\gamma).
\]
Since $l\ge g$, we have $k\le5$. Also $n\ge2k+1$ because
$h>b$. Thus $n\ge11k/5$.
Consequently $\gamma\le16k/(n+k)\le5$.
\end{proof}

\txt{Four spokes.}
At a source $v$ create four unit jobs to fresh vertices
$C_1,C_2,F_1,F_2$, called spokes. Join $C_1,C_2$ by a job of
weight $T$. For $i=1,2$ give $F_i$ an $h$ pin and add two
weight-$b$ jobs between $C_i,F_i$. If all spokes leave $v$, each
$F_i$ must send a $b$ to $C_i$ below $R$. Neither $C_i$ can then
take $T$.

Let $p_i$ count the $T$ job at $C_i$. The $C_i$ spoke costs
at least $p_i$ at $v$. The two $b$ jobs have count at least
$2p_i$ at $F_i$. At most ten of these occurrences can be in
rounds without the pin. Each remaining occurrence excludes the
spoke and uses a separate round. Hence the four spokes together
cost at least $3(p_1+p_2)-20=28$ at $v$.

\subsection{The recursive construction}\label{Depth-3}
A construction at a source is either the four spokes or the
following larger construction. Use fresh internal vertices at
every step. The only overlap between two connections in one
construction is their two specified endpoints.

\txt{A connection from $v$ to $X$.}
Choose an integer $m\ge1$ with $mg<b$, so $m\le5$.
Add a vertex $W$ with a pin of weight $T-mg$, $m$ unit jobs
between $v,W$, and one job $S$ of weight $b$ between $W,X$.
Put another construction at $W$. Every recursion must end
after finitely many steps.

If every input unit leaves $v$, job $S$ must go to $X$ below
$R$. Indeed, otherwise $W$ has load $T+b=R-g$, forcing every
spoke of its construction outward, which is impossible by induction.

\txt{The larger construction at $v$.}
Add $X,Y,A,B$ with an $h$ pin at $B$. Add three unit spokes
$vX,vA,vB$, a job $XY$ of weight $h$, a job $YA$ of weight $T$,
and two $AB$ jobs of weight $b$. Add two connections from $v$
to $X$, of types $i,j$ chosen independently. The spokes of this
construction are the three just listed and the $i+j$ input units.

If all spokes leave $v$, both connection outputs go to $X$.
Vertex $B$ already has $h+g$, so at least one $b$ goes to $A$.
Thus $A$ has at least $h$, forcing $YA$ to $Y$ and $XY$ to $X$.
The resulting load at $X$ is at least $2b+h+g=R$.
This completes the induction used above.

\txt{The LP quantities.}
For each connection let $q$ count $S$ at $W$ and let $c$
be the sum of input counts at $v$. By $mg<b$, $S$ cannot occur
with the pin, so $0\le q\le5$. Our inductive estimates will be
\begin{equation}\label{Depth:bounds}
             c\ge 2q+m-4,\qquad c\ge6q-32+5m .
\end{equation}
The second estimate controls large values of $q$ in connections
with many input units. These estimates will hold regardless of
the remaining jobs at the external vertices.

\subsection{The cost of a larger construction}\label{Depth-4}
Denote the two connections by indices $1,2$, with respective
types $i,j$ and counts $q_1,q_2,c_1,c_2$. Assume~\eqref{Depth:bounds}
for both. Write $p$ for the count of $YA$ at $A$ and $E$ for
the total count of the three direct spokes at $v$.

The $A$ spoke costs at least $p$. As for the four spokes,
the $B$ spoke costs at least $2p-10$. The count of $XY$ at
$X$ is at least $16-p$. In each round containing $XY$, at most
one of the two output jobs and the $X$ spoke together can occur.
In the other rounds all three may occur. The output jobs alone
have total count $32-q_1-q_2$ at $X$. Therefore the $X$ spoke
costs at least $32-q_1-q_2-2p$ at $v$. In particular,
\begin{align}
 E&\ge22+p-q_1-q_2,\\
 p&\ge16-q_1-q_2,\\
 E&\ge38-2q_1-2q_2\ge18.\label{Depth:E}
\end{align}
The second inequality follows by counting only outputs at $X$,
at most one with $XY$ and at most two without it.

The cost $C$ of all spokes at $v$ thus satisfies
\begin{equation}\label{Depth:C}
 C=E+c_1+c_2\ge30+i+j\ge32 .
\end{equation}

\txt{Using a construction at the middle vertex $W$.}
We now prove~\eqref{Depth:bounds} for a connection of type $m$ whose
construction at $W$ is already understood. Select any $d$ spokes
of that construction, with total count $Z$ at $W$.
The $m$ input jobs have count $16m-c$ at $W$.
With its pin, $W$ can take at most $m$ units. With $S$ it
can take at most six, since $h<7g$. Without either, at most
$\min(12,m+d)$ of the chosen and input units fit, since $T<13g$.
Subtracting the $m$ input places per round gives
\begin{equation}\label{Depth:local}
 c\ge Z-q\min(d,6-m)-(5-q)\min(d,12-m).
\end{equation}
Here we also used the bound of $d$ chosen units in any round and
at most $5-q$ rounds without either job.

\subsection{Proof at arbitrary depth}\label{Depth-5}
For a four-spoke construction use $Z\ge28$ in~\eqref{Depth:local},
obtaining $c\ge8+q\max(0,m-2)$. This implies both inequalities
in~\eqref{Depth:bounds} by checking $q=0,5$.

For a larger construction at $W$ use all its spokes and
$Z\ge32$ to obtain $c\ge32-q(6-m)-(5-q)(12-m)=6q-28+5m$.
This proves the second bound. Using just the three direct spokes
gives $c\ge18-15=3$. This proves the first bound when
$q\le(7-m)/2$.

For larger $q$, include the three direct spokes and optionally
the entire input group of either child. By~\eqref{Depth:local} we can
subtract $q(6-m)$ for the rounds with $S$ and $5-q$ per chosen
spoke for the other rounds without the pin. Choose each optional
group only if its net contribution is positive. From~\eqref{Depth:E},
\[
 c\ge23-(3-m)q+
 \sum_{a=1}^2\left[\max\{0,c_a-m_a(5-q)\}-2q_a\right],
 \qquad (m_1,m_2)=(i,j).
\]
A summand for type $t=m_a$ is at least
\[
 L_t(q)=\max\{tq-4t-4,\ (tq-32)/3\}.
\]
The first term follows from the first child bound. For the second,
the summand is at least both $-2q_a$ and $4q_a-32+tq$. Take
two thirds of the former and one third of the latter.

For $1\le q\le3$, $L_t(q)\ge(3q-25)/2$.
For $3\le q\le5$, $L_t(q)\ge2q-13$.
To verify, on each interval compare at its endpoints and at the
intersection $q=6-10/t$ of the two lines if inside. The minima
of the differences, in order $t=1,\ldots,5$, are
\[
 (3,1,1/2,4/3,2),\qquad(0,1,0,0,1).
\]
In the first interval the case still to check has $m\ge2$,
and we obtain $c\ge mq-2\ge2q+m-4$. In the second we obtain
$c\ge(1+m)q-3\ge2q+m-4$. This completes the induction.

\subsection{Closing the network}\label{Depth-6}
\begin{proof}[Proof of Theorem~\ref{Depth:main}]
At a network vertex let $n'$ count all network jobs received
in the LP. At most two can occur in a round since $b>g$.
If there are at most eleven spokes, their number in a round
with $a$ network jobs is at most
\[
 5(1-a)+6\,\mathbf{1}_{\{\text{pin absent}\}}.
\]
Indeed with the pin there can be zero or one network job,
leaving at most five or zero units respectively. Without it
the bounds are eleven, six and one. If $n'\ge16$, summing over
rounds gives at most $30$ spoke occurrences. A larger construction
requires at least $32$. Four spokes allow at most four units in
any round, so in that case one needs a sharper estimate.

For four spokes the pointwise bound is instead
$4(1-a)+5\,\mathbf{1}_{\{\text{pin absent}\}}$.
This gives at most $25$, contradicting the required $28$.
For twelve or more spokes, increase the first coefficient of the
indicator from six to seven, giving at most $35$. But now
$i+j\ge9$, so~\eqref{Depth:C} requires at least $39$.
Thus every vertex has $n'<16$. Summing within each component
shows that it has fewer edges than vertices. In particular
each component is a tree.

Orient every tree away from any root. Each vertex receives at
most one network job and can take its pin and one unit since
$h+b+g=T+g<R$. At a source of four spokes take the $C_1$ spoke
there. Give $C_1$ the $T$ job and one $b$, and $F_1$ the other
$b$ and its spoke. Give $C_2$ both $b$ jobs and its spoke and
$F_2$ its spoke. Every $F_i$ also takes its pin.

At a source of a larger construction take the $X$ spoke there.
Give $X$ both outputs and $XY$, for load $2b+h<R$.
Give $Y$ the $T$ job and split the two $AB$ jobs, leaving their
spokes at $A,B$ and the pin at $B$. Each middle vertex receives
its pin and all input jobs for load $T$ and can thus take one
spoke of its own construction. Recurse, using the private pin
orientations from Section~\ref{Depth-2}. All loads are strictly below $R$.
\end{proof}

\subsection{Exact integral optimum at any depth}\label{Depth-7}
This section is independent of the LP. Allow any $b>g$, including
$b\ge6g$, and keep $mg<b$ for every connection. Let $D$ be
the least maximum indegree of an orientation of the nonempty
network, counting only its network edges. Isolated vertices are
allowed. To compute $D$, test successive integers by assigning
each network edge to a slot at an endpoint, with that many
slots per vertex. This is bipartite matching.

\begin{thm}\label{Depth:exact}
For the graph including all attachments,
\[
 \OPT=\begin{cases}
 T+b,&D\le1,\\
 \max\{Db,R\},&D\ge2.
 \end{cases}
\]
\end{thm}
\begin{proof}
Every finite construction includes four spokes at some depth.
Below $T+b$, the $C_i$ taking the $T$ job cannot accept a $b$.
Its $F_i$ would then take the pin and both $b$ jobs, of weight
$h+2b=T+b$. This proves the first lower bound. If $D\le1$,
use an orientation of maximum indegree at most one and the
construction in Section~\ref{Depth-6}. Every displayed load there is at most
$T+b$ because $g<b$.

If $D\ge2$, some source receives two network jobs. Below $R$,
the pin is forced and the source has at least $h+2b=R-g$.
All spokes must leave it, contradicting Sections~\ref{Depth-2} and \ref{Depth-3}.
The lower bound $Db$ follows from the network itself.

For the converse use an orientation attaining $D$. At height $R$
we can remove every network pin from its source. Give $dz$ to $d$,
give $dp,pa$ to $p$, give $aB$ to $a$ and all $n$ equal jobs to $B$.
This uses at most $T+h=R$. Keep all other pins at their intended
vertices. Direct every spoke away from its source, including those
at every $W$. In the assignments of Section~\ref{Depth-6} the one additional
unit goes to $C_1$ or $X$, raising its load from $T+b$ to $R$.
Each $W$ still has load $T$. This realizes the claimed upper bound.
\end{proof}

For $b=6g$ and $D=2$ the integral value is $20g$.
Even a network with no edges needs $19g$ in its attachments.
The entire family is solvable in polynomial time, so it cannot
provide hardness above $3/2$ unless $\mathrm P=\mathrm{NP}$.

\subsection{A sharp bound at the actual LP optimum}\label{Depth-8}
Write $L$ for the least feasible configuration threshold. Now
allow $b\ge g$ and $mg\le b$ throughout. A pin bundle may consist
of arbitrary positive jobs of total weight at most $T$, provided
no partition gives two loads both strictly below $h$.
The integral proof in Section~\ref{Depth-7} uses exactly these bundle properties
and $g\le b$. To see this explicitly, a middle pin has size
$T-mg\ge T-b=h$. Even at equality, putting its job at $d$ forces
$dp$ to $p$ below $R$, since $h+T=R$. Then $pa$ goes to $a$ and
$aB$ to $B$, leaving strictly less than $h$ at each bundle endpoint.
Conversely, when a network pin is released at $R$, all bundle jobs
can go together to $B$, and $p$ can take $T+h$. With the pin kept
at its source the same bundle placement works. At the middle vertex
the pin and inputs still sum to $T$, and $T+g\le T+b<R$.
Thus the recursive orientations and both forcing arguments, including
the terminal lower bound even for an edgeless network, still apply.

\begin{thm}\label{Depth:full}
For all these networks and all finite depths, $\OPT/L\le20/13$.
For unequal bundle jobs the proof uses the finite rational check
in Section~\ref{Depth-10}. For equal bundle jobs the proof is analytic.
\end{thm}

We have $L\ge T$ because every pin includes a $T$ job.
Also $L\ge Db$. Indeed, if $L<Db$, each vertex can take at most
$D-1$ network jobs per configuration. The resulting fractional
assignment to $D-1$ slots per vertex gives an integral matching,
contrary to minimality of $D$. For $D=0$ the inequality is immediate.

For $D\le1$, $(T+b)/T<3/2$. For $D\ge2$ it suffices to show
$L\ge13R/20=T+(6g-b)/20$. If $b\ge6g$, this follows from $L\ge T$.
Otherwise suppose
\[
 L=T+\eta,\qquad 0\le\eta<(6g-b)/20\le g/4.
\]
Each pin still has count at least eleven. For equal jobs use
Section~\ref{Depth-2} with $k=\lfloor(b+\eta)/l\rfloor$. A $T$ job excludes
all bundle jobs because $l\ge g$. Again $k\le5$ and $n\ge2k+1$
since $b+\eta<6g$ and $b+\eta<h$. Section~\ref{Depth-10} treats unequal jobs.

A $T$ job still excludes every unit and every job of size at least
$b$. The bounds $T+\eta<13g$, $h+\eta<7g$ and $b+\eta<6g$ hold.
An $h$ job with a $b$ excludes a unit. Two $b$ jobs leave room
for just one unit. If $b-g>\eta$, three $b$ jobs do not fit.
The estimates in Sections~\ref{Depth-2}--\ref{Depth-6} therefore apply without change
if $b-g>\eta$ and every $b-mg>\eta$.

Two cases require further work. A middle pin may fit with its
output job. Also, three network jobs may now fit. We handle both
without imposing any spacing condition.

\subsection{When a middle pin fits with its output}\label{Depth-9}
Call a connection exceptional if $b-mg\le\eta$. For such a type
$m$, $T+\eta\le(2m+1)g+3\eta<(2m+2)g$. Thus a $W$ round
holds at most $2m+1$ units without either job, $m$ with just
the pin, zero with both, and $m+1$ with just $S$.
In fact with both it holds zero since $b\ge mg$ and $\eta<g$.
Subtracting $m$ input places and summing gives
\[
 c\ge C-5(m+1)+mq,
\]
where $C$ is the total cost of the construction at $W$.
Indeed each absence of the pin adds at most $m+1$ places to
the baseline $m$, and each $S$ subtracts $m$.
More precisely, if $I,J$ indicate absence of the pin and presence
of $S$, the four capacities above are $m+(m+1)I-mJ$.
The demand is $16m-c+C$ and the total capacity is at most
$16m+5(m+1)-mq$. This comparison does not assume disjoint events.

First let $b-g\le\eta$. Only type one exists. A network source
or a middle vertex can take at most $11\cdot1+5\cdot3=26$
units, using at most one with its pin. This contradicts the
28 required at the source of any terminal four spokes.
Indeed $T+\eta\le3g+3\eta<4g$ and with the network pin at most
$b+\eta\le g+2\eta<2g$ remains. The four-spoke count still holds
because each pair has just two $b$ jobs and $h+2b=T+b>T+\eta$.
This uses no restriction on the number of network jobs in a round.

Now $b-g>\eta$, so exceptional types have $2\le m\le5$.
Inductively require~\eqref{Depth:bounds} when $q\le5$, and
$c-2q\ge13$ when $q>5$. The latter case requires an exceptional
type. For all larger constructions we still have
$E\ge38-2q_1-2q_2$, hence $C\ge30+i+j$. If either child has
$q_a>5$, then $C\ge38+13-3=48$. We only use $E\ge18$
when both child counts are at most five. In particular, the
induction uses $c_a-2q_a\ge t-4\ge-3$ for a child of type $t$
in the ordinary range, and $13\ge t-4$ otherwise.

At an exceptional connection $C\ge28$, so
$c\ge23-5m+mq$. For $q>5$ this gives $c-2q\ge13$.
For $q\le5$ it gives $c\ge6q-32+5m$ by checking $q=5$.
It also gives $c\ge2q+m-4$ for $m\le4$, or for $m=5$ and
$q\ge1$. In the remaining case $m=5,q<1$, use $C\ge32$
for a larger construction. For four spokes the five rounds
without the pin can absorb at most twenty spoke occurrences.
The other eight or more occurrences each displace an input in
a pin round, since only five units fit there. Thus $c\ge8$.
For the bound at $q>5$, the excess over $13$ in the estimate for
$c-2q$ is exactly $(m-2)(q-5)$.

At a nonexceptional connection the old proof applies unless a
child has $q_a>5$. Then $C\ge48$ and $T+\eta<12g$ by the
exceptional child's type. Counting all units as in~\eqref{Depth:local}
gives
\[
 c\ge48-(5-q)(11-m)-q(6-m)=48-5(11-m)+5q .
\]
Indeed the exceptional child implies $b\le5g+\eta$, so that
$T+\eta\le11g+3\eta<12g$ and $h+\eta\le6g+2\eta<7g$.
The differences from the two required bounds are
$4m-3+3q$ and $25-q$, both positive since here $q\le5$.
Section~\ref{Depth-6} now gives $D\le1$, the desired contradiction.

\subsection{Unequal bundle jobs}\label{Depth-10}
Here we prove the remaining pin assertion. For each subset of
a pin bundle, exactly one of it and its complement has weight
at least $h$, since the total is at most $T<2h$ and the bundle
cannot split below $h$. Call this side winning. The losing side
weighs at most $b$. A job is pivotal if adding it to some losing
set makes that set winning. Every pivotal job weighs at least
$h-b=g$. Jobs that are never pivotal may be deleted without
changing the decision, one at a time. Thus the original decision
is determined by the pivotal jobs. On these jobs a winning set
still exceeds its complement by at least $g$.

\txt{A small representation.}
Divide the pivotal weights by $g$. Their total is less than
13 and every winning side exceeds its complement by at least
one. We claim that there are auxiliary weights of total $M\le11$
preserving all these margins of at least one.
Group jobs whose transposition preserves every decision.
This is an equivalence relation because transpositions within
a group generate all its permutations. Average the weights
over these permutations. All inequalities persist. Every group
weight is at least one. Two different groups differ by at least
one, since some exchange changes the decision and the signed
difference between the sides then changes by at least two.

Order the distinct group weights $w_1<\cdots<w_t$ and let $n_i$
be their multiplicities. Thus $\sum i n_i\le12$ and $t\le4$.
For a subset with $a_i$ copies in group $i$ we must have
\[
 \left|\sum_i(2a_i-n_i)w_i\right|\ge1.
\]
The finite calculation below finds, for every feasible choice
of signs below total 13, a point of total at most 11 with the
same signs. This proves the claim.

\txt{Counting with the auxiliary weights.}
A $T$ job excludes every pivotal job. With $pa$ present the bundle
jobs taken at $p$ weigh at most $b+\eta<h$ in actual weights.
Their pivotal part is therefore losing and has auxiliary weight
at most $(M-1)/2$. As in Section~\ref{Depth-2},
\[
 16M\le M(16-\gamma)+y(M-1)/2,\qquad y\le16-\gamma.
\]
Since $(M-1)/(2M)\le5/11$, this gives $\gamma\le5$ as needed.

\subsection*{Reproducing the finite check}
We give the complete rational enumeration. It is included to make the finite portion of the proof reproducible from this paper alone. The table counts all multiplicity patterns, including those with redundant groups.
\begin{enumerate}
\item Enumerate all positive multiplicities with $\sum i n_i\le12$.
Start at $w_i=i$. The constraints $w_1\ge1$, $w_{i+1}\ge w_i+1$
and $\sum n_iw_i\le13$ describe a simplex.
Its other vertices are obtained by increasing all weights from
one index onward by the same amount until the total is 13.
Indeed the successive excess increments above the lower bounds
are nonnegative with one weighted sum constraint.
\item For each possible subset vector, up to complementation,
branch on its two possible margin inequalities. Skip a row if
one inequality already holds throughout the current polytope.
\item Keep a generating list for the convex hull. To intersect
with a closed half-space, retain points on the allowed side and
all intersections of crossing segments with its boundary.
This is exact since every new vertex of the cut polytope is
either an old vertex or on a cut edge. Including extra intersections
does not change the hull.
\item Discard empty hulls and those whose minimum total is at
least 13. Otherwise continue until every row is decided.
A linear function has the same minimum on the generating list
and its hull.
\end{enumerate}

\begin{center}
\begin{tabular}{lrrrrrr}\toprule
Minimum total&1&3&5&7&9&11\\\midrule
Surviving cases&1&2&4&9&15&28\\\bottomrule
\end{tabular}
\end{center}
The following Python 3 listing performs the enumeration above with exact fractions. The vector \texttt{m} stores group multiplicities, \texttt{l} stores the signed subset coefficients, and \texttt{V} generates the current polytope. The two recursive calls impose opposite signs. The stopping rule discards only totals at least thirteen. The last assertion in \texttt{decide} tests the stated upper bound separately for each surviving region. Sorting the rows affects the work but leaves the feasible regions unchanged.
\begingroup\footnotesize
\begin{verbatim}
from fractions import Fraction as F
from collections import Counter
from itertools import product

def dot(x, y):
    return sum(a*b for a,b in zip(x,y))

def intersect(v,w,A,B):
    # A and B have opposite signs and are the affine slacks at v and w.
    return tuple((B*x-A*y)/(B-A) for x,y in zip(v,w))

def clip(V,l):
    vals = {v: dot(v,l)-1 for v in V}
    S = {v for v in V if vals[v]>=0}
    for v in V:
        if vals[v]>0:
            for w in V:
                if vals[w]<0:
                    u=intersect(v,w,vals[v],vals[w])
                    assert dot(u,l)==1
                    S.add(u)
    return S

def decide(V,rows,m,original):
    if not V or min(dot(m,v) for v in V)>=13:
        return []
    for i,l in enumerate(rows):
        if all(dot(x,l)>=1 for x in V) or all(dot(x,l)<=-1 for x in V):
            continue
        L=rows[i+1:]
        return (decide(clip(V,l),L,m,original)+
                decide(clip(V,tuple(-z for z in l)),L,m,original))
    best=min(V,key=lambda v:dot(m,v))
    assert all(abs(dot(best,l))>=1 for l in original)
    assert all(v>=1 for v in best)
    assert all(y-x>=1 for x,y in zip(best,best[1:]))
    assert dot(m,best)<=11
    return [dot(m,best)]

def bundles():
    cnt=Counter()
    for n in range(1,5):
        for m in product(*(range(1,12//j+1) for j in range(1,n+1))):
            b=tuple(map(F,range(1,n+1)))
            r=13-dot(m,b)
            if r<=0:
                continue
            V={b}
            for i in range(n):
                V.add(tuple(b[j]+(j>=i)*r/sum(m[i:]) for j in range(n)))
            rows=[]
            for a in product(*(range(j+1) for j in m)):
                l=tuple(2*x-y for x,y in zip(a,m))
                if l>=tuple(-z for z in l):
                    rows.append(l)
            rows.sort(key=lambda t:(abs(dot(b,t)),sum(abs(z) for z in t)))
            cnt.update(decide(V,rows,m,rows))
    assert cnt=={1:1,3:2,5:4,7:9,9:15,11:28}
    print('Minimum totals and case counts:',[(int(x),cnt[x]) for x in sorted(cnt)])

bundles()
\end{verbatim}
\endgroup
Thus every surviving region has a representative of total at most eleven. This finite argument concerns only the unequal-bundle upper bound. The lower-bound example in Section~\ref{ch:Twenty} uses explicit distributions throughout.

\clearpage\section{An asymmetric connection on fewer vertices}\label{ch:Relay}
\subsection{Result and idea}\label{Relay-1}
In Graph Balancing each job is an undirected edge with positive weight.
It must be assigned to one of its two distinct endpoints. Parallel jobs
are allowed. An orientation is such an assignment and its height is
the largest sum of assigned weights at any vertex.

For a proposed height $T$, a configuration at $v$ is a subset of incident
jobs of total weight at most $T$. The full configuration LP chooses a
probability distribution over these configurations at each vertex.
For each job, the two probabilities of including it must sum to one.
Using at least one instead gives the same feasibility test since we may
delete surplus occurrences. The LP value is the smallest feasible $T$.

\begin{thm}\label{Relay:result}
A planar multigraph with $3072$ vertices, $13057$ jobs, maximum degree
$17$ and weights in $\{1,2,7,8,13,15\}$ has full configuration LP
value $15$ and integral optimum $23$. Thus the integrality gap
for Graph Balancing and also for Restricted Assignment is at least
\[
  \frac{23}{15}=\frac32+\frac1{30}
      =\frac{75}{49}+\frac{2}{735}.
\]
\end{thm}
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} established approximation
hardness below $3/2$. Jansen, Land and Maack~\cite{jlm} exhibited the
configuration LP lower bound $3/2$ for two job sizes. Jansen and
Rohwedder~\cite{jr} proved an upper bound of $1.749$ for general
Graph Balancing and asked whether the gap could equal $3/2$.
The eligibility sets here also define a Restricted Assignment instance
with the very same configurations.

\txt{Construction in brief.}
There are 96 copies of one block. The copies are connected by 97
jobs of weight seven. Below height 23 each block accepts at most one.
The key is an asymmetric connection inside each block. It uses a
weight-two job at one end and a weight-seven job at the other.
These two jobs together need only $20/22$ of an occurrence at their
outer endpoints in the LP. This saving allows a little more than
one connecting job per block in expectation.

\note{This is a ratio for one graph. Theorem~\ref{Relay:result} does not
supply an integral YES instance of height 15 in a hardness reduction.}

\subsection{An attachment forcing a job}\label{Relay-2}
All distributions below use
$D=1056=48\cdot22=11\cdot96$ equally likely rounds. A round
at one vertex need not agree with the same numbered round elsewhere.
Only the counts of each job across its two endpoints must sum to $D$.

To attach a forced job of weight $s\in\{8,13\}$ at $z$, use four
fresh vertices $d,p,a,b$. Add jobs $dz,dp,pa,ab$ of weights
$s,15,8,15$, respectively, and fifteen distinct unit jobs between
$p$ and $b$. We call the job $dz$ the pin at $z$.

\begin{center}
\begin{tikzpicture}[vertex/.style={circle,draw=sea,fill=mist,thick,minimum size=8mm}]
\foreach \n/\x/\y in {z/0/0,d/2.1/0,p/4.2/0,a/7/1.1,b/7/-1.1}
\node[vertex] (\n) at (\x,\y) {$\n$};
\draw[very thick,rust] (z)--node[above]{$s$}(d);
\draw[thick] (d)--node[above]{$15$}(p)--node[above]{$8$}(a)--node[right]{$15$}(b);
\draw[double,double distance=2pt,thick] (p)--node[below left]{$15\times1$}(b);
\end{tikzpicture}
\end{center}

\begin{lem}
In every orientation of height at most $22$, the pin goes to $z$.
If it goes to $z$, the private vertices admit height $15$. At LP
height $15$ the pin can have count $720$ at $z$.
\end{lem}
\begin{proof}
If $d$ receives $dz$, the jobs $dp,pa,ab$ must go successively to
$p,a,b$, since $8+15=23$. The two endpoints of the fifteen unit
jobs can then take only seven each. This proves the forcing property.
For the converse send $dp,pa,ab$ to $d,p,a$ and all the units to $b$.

The following table gives the LP certificate on the private vertices.
\begin{center}
\begin{tabular}{cll}\toprule
Vertex & 336 rounds & 720 rounds\\\midrule
$d$ & $dz$ & $dp$\\
$p$ & $dp$ & $pa$ and seven unit jobs\\
$a$ & $pa$ & $ab$\\
$b$ & $ab$ & all fifteen unit jobs\\\bottomrule
\end{tabular}
\end{center}
At $p$ take consecutive groups of seven in a cyclic list of the
fifteen jobs, continuing from the previous stopping point. This gives
each job $720\cdot7/15=336$ occurrences at $p$ and $720$ at $b$.
The other jobs can be checked directly. The remaining count for $dz$
is $1056-336=720$ at $z$.
\end{proof}

\subsection{The asymmetric connection}\label{Relay-3}
The external vertices are $v$ and $X$. Add a vertex $W$ and two
pairs $C_i,F_i$ for $i=1,2$. Give $W$ a pin of weight $13$ and each
$F_i$ a pin of weight eight. The boundary jobs are $u=vW$ of weight
two and $t=XW$ of weight seven. Add four unit spokes from $W$ to
the four vertices of the pairs. Add a job $J=C_1C_2$ of weight
fifteen and two weight-seven jobs between each $C_i$ and $F_i$.

\begin{center}
\begin{tikzpicture}[site/.style={circle,draw=sea,very thick,minimum size=8mm,fill=mist},every node/.style={font=\small}]
\node[site] (w) at (0,0) {$W$};
\foreach \i/\s/\n/\lab in {1/-1/v/2,2/1/X/7}{
\node[site] (A\i) at (2.1*\s,1.4) {$C_\i$};
\node[site] (B\i) at (3.5*\s,0.3) {$F_\i$};
\node[site] (Z\i) at (2.5*\s,-1.4) {$\n$};
\draw[thick,sea] (w)--node[above]{$1$}(A\i);
\draw[thick,sea] (w)--node[below]{$1$}(B\i);
\draw[thick,double,double distance=2pt] (A\i)--node[fill=white]{$7,7$}(B\i);
\draw[thick,rust,->] (4.7*\s,0.3)--node[above]{$8$}(B\i);
\draw[thick] (w)--node[pos=.6,below]{$\lab$} (Z\i);}
\draw[thick] (A1)--node[above]{$15$}(A2);
\draw[thick,rust,->] (0,-1.55)--node[right]{$13$}(w);
\end{tikzpicture}
\end{center}
In this schematic the arrows represent pins. All omitted parts of
their attachments are private.

\begin{lem}\label{Relay:relay}
At height $22$ at least one of $u,t$ is received by its external
endpoint. At LP height $15$ these external counts may be
$240$ at $v$ and $720$ at $X$.
\end{lem}
\begin{proof}
If both jobs enter $W$, its load is $13+2+7=22$, so all spokes go
outward. Each $F_i$ then has nine already and cannot take both
sevens. Thus each $C_i$ has at least eight before $J$ is assigned.
There is no place for $J$.

For the LP, each $C_i$ takes $J$ in 528 rounds and both sevens and
its spoke in the other 528. Each $F_i$ takes both sevens with its
spoke in 336 rounds, the pin and one seven in 384 rounds, and the
pin and its spoke in 336 rounds. Split the single choices evenly.
Each seven has count $336+192=528$ there. Thus $W$ needs 528
occurrences of each $C$ spoke and 384 of each $F$ spoke.

Write $c_i,f_i$ for the respective spokes. Complete the distribution
at $W$ as follows, writing $P$ for its pin.
\begin{center}
\begin{tabular}{rllr}\toprule
Count & Other jobs & Spokes & Load\\\midrule
336 & $u,t$ & all four & 13\\
480 & $P,u$ & none & 15\\
144 & $P$ & $c_1,c_2$ & 15\\
48 & $P$ & $c_1,f_1$ & 15\\
48 & $P$ & $c_2,f_2$ & 15\\\bottomrule
\end{tabular}
\end{center}
The spoke counts agree. The counts at $W$ of $u,t$ are 816 and 336,
leaving 240 and 720 outside, as asserted.
\end{proof}

\subsection{The complete block}\label{Relay-4}
Create three vertices $v,A,X$, each with a weight-eight pin. Add
eight unit jobs between $v$ and $A$, a weight-seven link $L=AX$,
and a unit job $e=vX$. Insert the asymmetric connection between $v$
and $X$ from Section~\ref{Relay-3}. The only jobs linking this block to others
will be weight-seven jobs at $v$.

\begin{center}
\begin{tikzpicture}[site/.style={circle,draw=sea,very thick,minimum size=8mm,fill=mist}]
\node[site] (v) at (0,0) {$v$};
\node[site] (a) at (2.5,1.35) {$A$};
\node[site] (x) at (5,0) {$X$};
\node[draw=sea,rounded corners,thick,fill=mist] (w) at (2.5,-1.3) {Section~\ref{Relay-3}};
\draw[thick,double,double distance=2pt] (v)--node[above left]{$8\times1$}(a);
\draw[thick] (a)--node[above right]{$L:7$}(x)--node[above]{$e:1$}(v);
\draw[thick] (v)--node[below left]{$u:2$}(w)--node[below right]{$t:7$}(x);
\draw[very thick,rust] (-2.4,0)--node[above]{$7$}(v);
\end{tikzpicture}

{\small The red line shows one network job. The three pins are omitted.}
\end{center}
If two network jobs enter $v$ at height 22, the pin and those jobs
already give $8+14=22$. All eight unit jobs go to $A$, $e$ goes to
$X$ and $u$ goes to $W$. Therefore $A$ cannot accept $L$ since
$8+8+7=23$. Lemma~\ref{Relay:relay} sends $t$ to $X$, giving $X$ load
$8+1+7+7=23$. This contradiction proves the local capacity of one.

\subsection{How to exceed one network job in the LP}\label{Relay-5}
We show that $v$ can take $1067$ occurrences of network jobs in
$1056$ rounds. Section~\ref{Relay-6} specifies which jobs these are. For now we
only need their counts per round. Let $U$ denote the eight unit jobs
between $v$ and $A$. In the table $P$ always denotes the current pin.
\begin{center}
\begin{tabular}{crlr}
\toprule Vertex & Count & Jobs & Load\\\midrule
$A$&336& $L$, all eight of $U$ &15\\
&107& $P,L$ &15\\
&613& $P$, seven of $U$ &15\\\midrule
$X$&336& $L,t,e$ &15\\
&277& $P,L$ &15\\
&384& $P,t$ &15\\
&59& $P,e$ &9\\\midrule
$v$&336& two network jobs, $e$ &15\\
&395& $P$, one network job &15\\
&240& $P,e,u$, four of $U$ &15\\
&84& $P,e$, six of $U$ &15\\
&1& $P,e$, five of $U$ &14\\\bottomrule
\end{tabular}
\end{center}

\txt{Checking the shared jobs.}
Every vertex takes its pin 720 times. The link $L$ gets counts
$443$ and $613$. The job $e$ gets $395$ at $X$ and $661$ at $v$.
The counts of $t$ and $u$ are precisely the external counts from
Lemma~\ref{Relay:relay}. The total number of occurrences of $U$ is
\[
 (336\cdot8+613\cdot7)+(240\cdot4+84\cdot6+5)
 =6979+1469=8D.
\]
To obtain the individual counts, write the jobs of $U$ on a circle.
Process all rows using $U$ at $A$, then those at $v$, reading the
required number of consecutive jobs and continuing from the previous
position. No row repeats a job and each occurs $D$ times.

\txt{Where the surplus comes from.}
The last 325 rounds at $v$ have room for $325\cdot6$ units after
$P,e$. The asymmetric connection consumes $2\cdot240$ units, leaving
1470. The bundle needs 1469. This one unit of slack verifies the
budget. The network gets $336\cdot2+395=D+11$ occurrences.

\subsection{Closing the network}\label{Relay-6}
Use two common endpoints and three internally disjoint paths of
lengths $32,32,33$. There are $97$ edges and $2+31+31+32=96$
vertices. Replace each vertex by a block, using its $v$ for the
network jobs. The integral lower bound follows because 97 jobs
cannot enter 96 vertices with capacity one each.

\txt{Network marginals.}
Order the paths from the first common endpoint to the second.
For a path of length $m$ index its edges by $j=0,\ldots,m-1$.
Give job $j$ count $a+11j$ at the nearer endpoint and the remaining
$D-a-11j$ at the farther endpoint, using
\[
 (m,a)=(32,355),\ (32,356),\ (33,356).
\]
Every internal vertex gets $D+11$. The first common endpoint
gets $355+356+356=1067$, and the second gets
$3D-1067-11(31+31+32)=1067$.
All individual counts are between 336 and 720. Choose any two
incident jobs for the 336 double rounds at each vertex and deduct
336 from each of their prescribed counts. The remaining counts are
nonnegative and sum to 395, as required for the single rounds.
The supplied code may distribute the pairs differently while meeting
exactly the same counts. Weight fifteen is present, so the LP
optimum is exactly fifteen.

\txt{Integral upper bound.}
Direct one path toward the first common endpoint and the other two
toward the second. Each $v$ receives at most two network jobs. Send
all $U$ to $A$, $e$ to $v$, $L,t$ to $X$ and $u$ to $W$. Each pin
goes to its designated vertex. The resulting loads at $v,A,X$ are
at most $23,16,22$. Direct all spokes away from $W$, split each
pair of sevens evenly, and assign $J$ to $C_1$. This gives loads
$15,23,8,16,16$ at $W,C_1,C_2,F_1,F_2$, respectively.
Section~\ref{Relay-2} completes all private vertices.

\txt{Size and planarity.}
Each block has eight main vertices and six attachments with four
private vertices each. It has $6\cdot19+10+11=135$ internal jobs.
Thus there are $96\cdot32=3072$ vertices and $96\cdot135+97=13057$
jobs. The largest degree is 17 at $p$ in each attachment.
The network is planar. Each block attaches at just one vertex.
Inside a block, draw $v,A,X,W$ on a quadrilateral with diagonal
$vX$. The remaining four vertices at $W$ form a path with doubled
end edges and spokes to $W$. The pins attach at single vertices.
These drawings prove planarity and complete Theorem~\ref{Relay:result}.

\subsection{Interpreting the smaller example}
\txt{Why the ratio does not imply approximation hardness.}
A reduction would need a satisfiable case of integral height fifteen.
Even deleting all the network jobs here fails that test. At height
fifteen $A$ and $X$ both have an eight, so wherever $L$ goes,
one of them is full. More directly, in the asymmetric connection
one $C_i$ must take the fifteen, forcing both sevens to $F_i$,
where $8+14>15$. Thus the internal graph alone already exceeds
the desired YES height. The integral gap question in a reduction
remains separate from the LP question.
\clearpage\paragraph{Funding.} Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project number 453769249, Fine-grained complexity and algorithms for scheduling and packing.

\paragraph{Use of AI.} The author developed these results in collaboration with ChatGPT. AI assistance included exploring proof strategies, checking inequalities and examples, and preparing the exposition. These checks do not constitute independent verification. The results are presented for review.

\end{document}